\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Murphy's law and undecidable monodromy for rational threefolds and their derived categories}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{question}{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\mathbbm}[1]{\mathbf{#1}}

\title[Murphy's law and undecidable monodromy]{Murphy's law and undecidable monodromy for rational threefolds and their derived categories}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
Every singularity type of finite type over the integers occurs
simultaneously on the full geometric and Artinian Morita deformation
spaces of a smooth projective rational threefold with integral Tate
motive and a full exceptional collection. Every finitely presented
group occurs effectively as the local regular-locus fundamental group
of such a common base. On one fixed germ, both null-homotopy of
loops and detection by finite-dimensional monodromy are undecidable.
There is no computable bound on the least detecting rank. In
characteristic different from two, the Gaussian map computes all
bivectors after point blowups of projective three-space. Nine general geometric points kill all
bivectors in every characteristic and eight never suffice. Over
$\mathbb F_2$ even all fifteen rational points leave four bivectors,
but a degree-nine \'etale centre suffices. A rigid forty-object
example has both deformation
rings equal to $\mathbb F_2$ and a nonzero categorical obstruction
to lifting over $\mathbb Z/4$.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

The full deformation spaces of rational threefolds and their
derived categories can carry arbitrary algebraic singularities.
For the threefolds constructed here, every categorical deformation
comes from a unique geometric deformation.  This identification
holds over all local Artinian coefficient rings and therefore
retains mixed-characteristic obstructions, nilpotent equations and
the order at which a deformation stops lifting.

A singularity type is an equivalence class of pointed schemes
under smooth morphisms.  Murphy's law means that every singularity
type on a scheme of finite type over $\mathbb Z$ occurs in the
spaces under consideration.  A geometric deformation includes an
identification of the special fibre.  A categorical deformation is
a smooth proper linear DG category together with a Morita equivalence
of its derived special fibre with the given perfect category.
Categorical morphisms are Morita equivalences modulo invertible
natural transformations.  The coefficient rings are ordinary
commutative local Artinian rings with identified residue field;
they may have mixed characteristic.

\begin{maintheorem}\label{main:categorical-threefold-universality}
Every singularity type of finite type over $\mathbb Z$ occurs
simultaneously in the full geometric and smooth proper Morita
deformation spaces of a smooth projective rational threefold $Y$
and $\operatorname{Perf}(Y)$.  Their full deformation functors are
naturally isomorphic over every Artinian coefficient ring.
The threefold may be chosen with
\[
 H^0(Y,T_Y)=H^0(Y,\bigwedge^2T_Y)=0,
 \qquad H^i(Y,\mathcal O_Y)=0\quad(i>0),
\]
and with a full exceptional collection.

More precisely, the complete geometric deformation base is a
smooth enlargement of an anchored point--line incidence source,
and that same complete ring prorepresents the full categorical
deformation functor.  The passage from the geometric incidence
construction to the categorical conclusion needs at most $45$
additional point blowups, after a finite separable field extension
if necessary.

If $Y$ is obtained from $\mathbb P^3$ by $a$ point blowups and
$b$ smooth rational-curve blowups, then, with $c=1+a+b$,
\[
 M(Y)=\mathbf1\oplus\mathbb L^{\oplus c}
            \oplus(\mathbb L^2)^{\oplus c}\oplus\mathbb L^3.
\]
Every categorical deformation $\mathcal C_R$ has a full relative
exceptional collection of length $N=4+2a+2b$, and every additive
or localizing invariant satisfies
\begin{equation}\label{eq:main-categorical-fixed-invariants}
                     E(\mathcal C_R)\simeq E(R)^{\oplus N},
\end{equation}
compatibly with coefficient change and natural transformations.
\end{maintheorem}

Here $M(Y)$ is the integral Chow motive and $\mathbb L$ is the
Lefschetz motive.  The relative exceptional collection has self-Hom
complexes $R$, zero reverse Hom complexes, and generates the full
perfect category.  Its semiorthogonal decomposition proves
\eqref{eq:main-categorical-fixed-invariants} for the universal additive
and localizing motives.  The formula includes integral nonconnective
K-theory, the complete derived Hochschild mixed complex, topological
Hochschild homology as a cyclotomic spectrum, and their natural
cyclic, topological cyclic and trace constructions.  It applies
to the actual nonreduced deformation ring.

\begin{maintheorem}\label{main:categorical-arithmetic}
For every prime $p$ and $m\geq1$, there are a finite field $k$ of
characteristic $p$ and a threefold as in
Theorem~\ref{main:categorical-threefold-universality} whose full
geometric and categorical deformation functors have representing ring
\[
                        W(k)/(p^m)[[u_1,\ldots,u_s]].
\]
For every local Artinian ring $R$ with identified residue field $k$,
a geometric lift exists if and only if a smooth proper categorical
lift exists, and both conditions are equivalent to $p^mR=0$.
All ramified coefficient rings are included.

In every characteristic and for each $m\geq2$, the same class
contains a deformation over $k[t]/(t^m)$ whose geometric and
Hochschild first-order classes are nonzero and which has no
geometric or smooth proper categorical lift to $k[t]/(t^{m+1})$.
Formula~\eqref{eq:main-categorical-fixed-invariants} holds over the
entire obstructed coefficient ring.
\end{maintheorem}

\begin{maintheorem}\label{main:rigid-categorical-fano}
There is a smooth projective rational threefold $Z/\mathbb F_2$
obtained by nine rational-point blowups and nine rational-curve
blowups of $\mathbb P^3$ such that both full deformation functors
are prorepresented by $\mathbb F_2$.  It has
\[
 H^0(T_Z)=H^1(T_Z)=H^0(\bigwedge^2T_Z)=0,
 \qquad HH^1(Z)=HH^2(Z)=0,
\]
Tate multiplicities $(1,19,19,1)$ and a full exceptional collection
of length $40$.

Over every local Artinian ring $R$ with residue field $\mathbb F_2$,
it has exactly the constant geometric and categorical deformation
when $2R=0$, and has neither kind of deformation when $2R\ne0$.
The obstruction across $\mathbb Z/4\twoheadrightarrow\mathbb F_2$
is a nonzero element of $HH^3(Z)$.
\end{maintheorem}

\subsection{Groups and monodromy on the common deformation space}
On the regular locus of one fixed deformation germ, even deciding
whether some finite-dimensional representation detects a given loop
is impossible. The source of this complexity is the local fundamental
group of the deformation space. The threefold itself is rational.

For a normal pointed complex germ $(D,d)$ let
$\pi_1^{\rm reg}(D,d)$ denote the fundamental group of its regular
locus in a sufficiently small representative. An algebraic
miniversal chart is a finite-type pointed scheme with a family
whose completion is a miniversal deformation.

For a field $F$, a rank-$r$ local system has monodromy
$\rho:\pi_1\to\operatorname{GL}_r(F)$.  It detects a loop $\gamma$
when $\rho(\gamma)\ne I$, is nontrivial when its image is nontrivial,
and is faithful when $\rho$ is injective.

\begin{maintheorem}\label{main:fixed-germ-monodromy-rank}
There is one smooth projective rational threefold $Y_*/\mathbb Q$,
one actual algebraic miniversal chart for its common full geometric
and ordinary Artinian Morita deformation germ, and one fixed finite
based simplicial model $K_*$ of the local regular locus, with the
following properties.

For every fixed coefficient field $F$, the existence of a
finite-dimensional $F$-local system detecting an input based edge
loop in $K_*$ is undecidable.  The same assertion holds for complex
unitary detection and for detection by the trace of complex or
rational monodromy.  All these unrestricted-rank detection questions
have the same answer on every loop.

For each specified complex rank, detection is decidable.  There is
no computable function of edge length which bounds the least
detecting rank on the detectable loops.  This absence of a bound
holds for every fixed coefficient field, for unitary detection,
and for trace detection in characteristic zero.

The threefold has no global vector fields or bivectors, a full
exceptional collection and an integral Tate Chow motive.  Every
existing ordinary Artinian categorical deformation retains a full
relative exceptional collection and the corresponding decomposition
of every additive or localizing invariant into copies of the
coefficient-ring invariant.
\end{maintheorem}

The fixed object in this theorem comes from a finitely presented
group whose finite-residual membership problem is undecidable.
The proof makes the passage from group words to edge loops
effective.  The following construction supplies the geometric
realization and the further decision problems.

\begin{maintheorem}\label{main:effective-common-deformation-group}
There is a total computable procedure taking a finite presentation
of a group $G$ to a smooth projective rational threefold
$Y/\mathbb Q$, a point-and-curve blow-up description of $Y$,
and an explicit algebraic miniversal chart $(D,d)$ for both its
full geometric deformation problem and the full ordinary Artinian
Morita deformation problem of $\operatorname{Perf}(Y)$.

The threefold has no infinitesimal automorphisms or global
bivectors and has a full exceptional collection.  After base
change to $\mathbb C$,
\[
 (D,d)^{\rm an}\simeq(Z,0)^{\rm an}\times(\mathbb C^a,0),
 \qquad \pi_1^{\rm reg}(D_{\mathbb C},d)\simeq G,
\]
where $(Z,0)$ is an isolated normal three-dimensional singularity.
In particular, $D$ is normal near $d$ and its singular locus is
smooth of codimension three.  The algorithm also returns a finite
simplicial model for its local regular locus.

If the construction uses $u$ point blow-ups and $v$ smooth
rational-curve blow-ups, put $c=1+u+v$ and $N=4+2u+2v$.
Its integral Chow motive is
\[
 M(Y)=\mathbf1\oplus\mathbb L^{\oplus c}
       \oplus(\mathbb L^2)^{\oplus c}\oplus\mathbb L^3.
\]
Every categorical deformation $\mathcal C_R$ has a full relative
exceptional collection of length $N$, and every additive or
localizing invariant satisfies
\[
                       E(\mathcal C_R)\simeq E(R)^{\oplus N},
\]
compatibly with changes of coefficient ring and natural
transformations.
\end{maintheorem}

Here $\mathbb L$ denotes the Lefschetz motive.  The invariant
formula includes integral nonconnective K-theory, the complete
Hochschild mixed complex and topological Hochschild homology as a
cyclotomic spectrum.  It holds over the actual nonreduced
coefficient ring of each existing categorical deformation.
The number of exceptional objects depends on the input group;
the geometric dimension is always three.

\begin{maintheorem}\label{main:all-rank-local-system-existence}
On the effective class in
Theorem~\ref{main:effective-common-deformation-group}, the existence
of a nontrivial finite-dimensional local system on the local regular
deformation locus is undecidable over every fixed field and for
complex unitary local systems.  These existence questions have the
same answer for all coefficient fields on every instance.
The conclusions hold with the actual chart, its family and a finite
simplicial model supplied.  No computable function of that finite
input bounds the least nontrivial rank whenever a local system
exists.

For each fixed positive integer $r$ and each fixed field $F$, the
existence of a faithful rank-$r$ $F$-local system on these loci is
undecidable.  The same conclusion holds for faithful unitary
monodromy and for unrestricted rank.
\end{maintheorem}

A fixed-rank detection test uses all generator matrices, their
inverses and all relations, together with one polynomial
nonvanishing condition.  Faithfulness quantifies over every group
element.  The proofs treat these conditions separately and give
all-field rank obstructions without assuming a procedure for
rational points on general algebraic schemes.

\begin{maintheorem}\label{main:undecidable-common-deformation-topology}
On the class in Theorem~\ref{main:effective-common-deformation-group},
there is no algorithm deciding whether the local regular
deformation locus is simply connected.  There is also no algorithm
deciding whether it has a connected finite-sheeted covering of
degree greater than one.  Both conclusions hold when the explicit
algebraic miniversal chart and its family are part of the input.

There is one fixed such rational threefold and one fixed finite
simplicial model of its local regular deformation locus for which
null-homotopy of based edge loops is undecidable.
These assertions apply equally to its full geometric and ordinary
Artinian Morita deformation spaces.
\end{maintheorem}

The local group concerns the deformation space; the threefold
itself is rational and has the displayed Tate motive.

\begin{maintheorem}\label{main:gaussian-nine-point-formula}
Let $k$ have characteristic different from two, let $Z$ be a finite
set of distinct rational points of $\mathbb P^3_k$, and put
$X=\operatorname{Bl}_Z\mathbb P^3$.  For the Gaussian map
$\Gamma(f\wedge g)=f\,dg-g\,df$, natural pushforward identifies
\[
 H^0(X,\bigwedge^2T_X)
 =\Gamma\!\left(\bigwedge^2H^0(\mathbb P^3,\mathcal I_Z(2))\right).
\]
If $h=h^0(\mathcal I_Z(2))$, the dimension is $\binom h2$.
Nine points imposing independent conditions on quadrics therefore
kill all bivectors, whereas at most eight point centres never do.
For any preceding sequence of point and curve blow-ups of
$\mathbb P^3$, nine additional points in its isomorphism locus
suffice after a finite separable ground-field extension if needed;
over an infinite field no extension is needed.  They add $27$
smooth deformation parameters.
\end{maintheorem}

Theorem~\ref{biv:two} proves the optimal bound of nine geometric
points also in characteristic two. It replaces the Gaussian map
by interpolation of quartic differentials and determines exactly
when the nine points can be rational.

\subsection{Proof and previous work}

The scheme-theoretic Mn\"ev theorem of Lee and Vakil
\cite[Theorem~1.2]{LeeVakil2013} supplies the arbitrary equations.
Vakil's Murphy's law theorem already realizes arbitrary singularity
types in other deformation spaces of smooth projective varieties
and gives prescribed Witt-length obstructions
\cite[Theorem~1.1]{Vakil2006}.  Achinger and Zdanowicz construct
rational threefolds that have no lift to a ring in which $p$ is
nonzero, together with strong cohomological properties
\cite[Theorem~3.1]{AchingerZdanowicz2017}.  Their deformation-descent
results, especially Proposition~4.3, enter the present reconstruction.
The geometric construction here keeps dimension three, recovers
the full incidence problem intrinsically, and realizes every
threshold $p^mR=0$.  Smooth projective geometrically rational
surfaces have unobstructed geometric deformations, including in
mixed characteristic, so three is the minimal geometric dimension.

The categorical comparison uses the actual obstruction map.
The local-to-global diagonal Ext spectral sequence gives
$HH^2(Y)=H^1(Y,T_Y)$ and an injection
$H^2(Y,T_Y)\hookrightarrow HH^3(Y)$ once the indicated cohomology
and bivectors vanish.  A \v Cech--bar calculation identifies the
geometric gluing defect with its Hochschild associator, with
coefficient one.  The comparison of the diagonal, diagram and
categorical Hochschild complexes is due to Lowen and Van den Bergh
\cite{LowenVanDenBergh2005}.  Hu proves a related first-order
comparison for strong exceptional collections of vector bundles
in characteristic zero \cite[Theorem~1.2]{Hu2019}.

Keller and Lowen explain the curvature issue that prevents a
general identification of Morita deformations with all Hochschild
classes \cite{KellerLowen2009}.  Here every exceptional object
lifts uniquely in any existing categorical deformation, by its
vanishing self-Ext groups.  The full directed $A_\infty$ model has
no possible curvature term, and its integer bar equations give
the complete lifting calculus over arbitrary Artinian rings.
The tangent isomorphism and the obstruction injection then identify
the two full deformation functors by induction over small extensions.

The exceptional collections and motive formulas use Orlov's
projective-bundle and blowup decompositions \cite{Orlov1993}, with
the arbitrary-base categorical statements supplied by Khan
\cite[Theorems~B and~C]{Khan2020}.  The exceptional collections
in this paper are full; their construction requires no strongness
or line-bundle hypothesis.

\section{Arbitrary deformation singularities in rational threefolds}
\label{sec:rational-threefold-universality}

All deformation functors below retain an identification of the special
fibre.  No divisor, centre, projective embedding or exceptional object
is included in the deformation problem of the final variety.  For a
field $k$, coefficient rings are local Artinian rings with identified
residue field $k$; every map considered induces the identity on that
field.  In particular, when $k$ is finite this includes all ramified
mixed-characteristic coefficient rings.

\begin{theorem}\label{thm:rational-threefold-murphy}
Every singularity type of finite type over $\mathbb Z$ occurs, up to
smooth parameters, as the full deformation space of a smooth
projective rational threefold.  The realizing threefolds $Y$ can be
chosen with
\[
 H^0(Y,T_Y)=0
\]
and with a full exceptional collection of perfect complexes.
They are obtained from $\mathbb P^3$ by blowing up finitely many
rational points and then smooth rational curves.

More precisely, start with an anchored point--line incidence scheme
$X$ and a point $x$ on it.  After adding auxiliary lines with smooth
parameters, and after a finite separable residue-field extension if
necessary, there is a pointed scheme $(X^+,x^+)$ smooth over $(X,x)$
and a threefold $Y$ such that, naturally over every coefficient ring,
\begin{equation}\label{eq:threefold-full-formal-functor}
 \operatorname{Def}_Y
 \simeq \widehat{(X^+\times\mathbb A^2)}_{(x^+,0)}.
\end{equation}
The right side denotes the functor of points in the indicated formal
neighbourhood.  In particular its complete local ring prorepresents
the full isomorphism-class deformation functor of $Y$.
Every deformation in this functor is projective.

If $a$ points and $b$ curves are blown up, the integral Chow motive is
\begin{equation}\label{eq:threefold-integral-tate-motive}
 M(Y)\simeq\mathbbm1\oplus
       (\mathbb L\oplus\mathbb L^2)^{\oplus(1+a+b)}
       \oplus\mathbb L^3.
\end{equation}
The full exceptional collection has length $4+2a+2b$.
\end{theorem}

The assertion concerns full ordinary geometric deformations.  The
exceptional collection in this theorem is not required to be strong
or to consist of line bundles.  The proof identifies the full geometric deformation functor.

\subsection{Recovering a blowup over every Artinian base}

We give the required deformation comparison explicitly.  It refines
the usual descent of deformations along a morphism with trivial
higher direct images; see
\cite[Proposition~4.3]{AchingerZdanowicz2017} and its references.

\begin{lemma}\label{lem:full-blowup-deformation-comparison}
Let $Z$ be a smooth closed subscheme of a smooth scheme $X$ over a
field, of codimension at least two, and let
$f:Y=\operatorname{Bl}_Z X\to X$ have exceptional divisor $E$.
Blowing up induces an equivalence between deformations of the pair
$(X,Z)$ and deformations of $Y$, over local Artinian coefficient
rings with the given residue field.  A disconnected centre may be
replaced by its labelled connected components.

If $D\subset X$ is a smooth divisor containing $Z$, and $D'$ is its
strict transform, the same equivalence retains $D$ whenever $D'$ is
retained.  In the case where $Z$ is a divisor in $D$, the map
$D'\to D$ is an isomorphism.  These assertions also retain any
additional closed subschemes whose indicated direct images are
structure sheaves and whose higher direct images vanish.
\end{lemma}

\begin{proof}
The normal line bundle of $E$ in $Y$ restricts to
$\mathcal O(-1)$ on every projective-space fibre of $E\to Z$.
The projective-bundle formula therefore gives
\[
 H^i(E,N_{E/Y})=0\qquad(i\geq0).
\]
Across a small extension of coefficient rings, the obstruction and
ambiguity for lifting an embedded smooth Cartier divisor are in
$H^1(N_{E/Y})$ and $H^0(N_{E/Y})$, tensored with the extension
kernel.  Consequently every deformation $Y_R$ contains a unique
flat Cartier divisor $E_R$ lifting $E$.  This construction is natural.
All its fibres are smooth, so $E_R$ is smooth over $R$.

Here are the descent and inverse steps, including nilpotents.
On the fixed underlying topological space of $X$ put
\[
 \mathcal O_{X_R}=f_*\mathcal O_{Y_R},\qquad
 \mathcal O_{Z_R}=f_*\mathcal O_{E_R}.
\]
For the original blowup,
\[
 Rf_*\mathcal O_Y=\mathcal O_X,
 \qquad Rf_*\mathcal O_E=\mathcal O_Z,
 \qquad Rf_*\mathcal O_Y(-E)=\mathcal I_Z.
\]
The last equality includes vanishing in positive degrees.  On an
affine open of $X$ these facts and induction over small extensions
show that the corresponding sections of the lifted sheaves are
flat over $R$, reduce to the original sections and have no positive
cohomology.  Localizing these section rings commutes with the
construction, so they define schemes $X_R$ and $Z_R$.  The same
argument proves base-change compatibility and the exact sequence
\[
 0\longrightarrow f_*\mathcal O_{Y_R}(-E_R)
  \longrightarrow\mathcal O_{X_R}
  \longrightarrow\mathcal O_{Z_R}\longrightarrow0.
\]
Thus $Z_R\subset X_R$ is a flat closed subscheme.  Their special
fibres are smooth, so $X_R$ and $Z_R$ are smooth over $R$, and the
immersion is regular of the original codimension.

Write $\mathcal I_R$ for its ideal.  The adjunction map
\[
 f^*\mathcal I_R\longrightarrow\mathcal O_{Y_R}(-E_R)
\]
is surjective: it is so on the special fibre, and its cokernel
vanishes by Nakayama's lemma.  The ideal generated on $Y_R$ is
therefore invertible.  The universal property of blowing up gives
\[
 Y_R\longrightarrow\operatorname{Bl}_{Z_R}X_R.
\]
Both sides are flat over $R$, and the map reduces to the original
isomorphism.  It is an isomorphism over $R$: its underlying
topological map is the special-fibre homeomorphism, and induction
through the maximal-ideal filtration proves that its map of
structure sheaves is an isomorphism.  This constructs the inverse
on objects.  Uniqueness of $E_R$ and the pushforward construction
also give the inverse on isomorphisms.

For the assertion about $D$, the divisors $D'$ and $E$ meet
transversely.  Their intersection $F$ is the exceptional divisor
of $\operatorname{Bl}_Z D\to D$ when the centre has codimension at
least two in $D$; when $Z$ is a divisor in $D$, $F\to Z$ is an
isomorphism.  In either case
\[
 Rf_*\mathcal O_{D'}=\mathcal O_D,
 \qquad Rf_*\mathcal O_F=\mathcal O_Z.
\]
Any lifted pair of divisors still has flat intersection $F_R$:
lifts of their local regular-sequence equations remain regular
sequences over the Artinian base and have flat quotient.
Pushforward now constructs $D_R$ and the incidence $Z_R\subset D_R$.
Indeed $F_R\subset E_R$ induces a quotient between two flat
structure-sheaf deformations of $Z$, hence an isomorphism; its
image is exactly $Z_R$.  The map $D'_R\to D_R$ is the appropriate
blowup by the same invertible-ideal argument, and is an isomorphism
when the centre is Cartier in $D_R$.

The section-ring and flat-intersection arguments apply to each
additional subscheme and to every inclusion among them.  This
proves the last assertion.  Every operation commutes with changing
$R$, because the relevant direct-image sheaves are flat with the
stated cohomology vanishing.
\end{proof}

\subsection{A plane that lifts uniquely}

Let $p_1,\ldots,p_s$ be distinct points of a plane
$D_0=\mathbb P^2\subset\mathbb P^3$, with four of them forming
the fixed projective frame of the incidence scheme.  Let
$\ell_1,\ldots,\ell_b$ be distinct labelled lines in that plane.
All prescribed point--line incidences and nonincidences are retained.
Write $d_i$ for the number of these lines containing $p_i$.
We will arrange that $d_i\geq2$.

Also choose two points outside the plane.  In homogeneous coordinates
with $D_0=(x_3=0)$ choose
\[
 O=[0,0,0,1],\qquad T=[1,0,0,1].
\]
First blow up the $s+2$ disjoint points.  Write
$D=\operatorname{Bl}_{p_1,\ldots,p_s}\mathbb P^2$ for the strict
transform of the plane, $H$ for its hyperplane class, and $E_i$ for
its exceptional curves.  Next blow up the strict transforms of
$\ell_1,\ldots,\ell_b$, in a fixed order.

Every line centre is a Cartier divisor in the current transform
of $D$.  Blowing up that divisor inside $D$ is the identity.
Consequently $D$ remains the same smooth surface throughout all
line blowups.  In particular every later line centre remains
isomorphic to $\mathbb P^1$, even when it meets earlier line
centres.  No restriction on unlabelled intersections or multiple
intersections among the lines is introduced.

\begin{lemma}\label{lem:rigid-plane-normal-bundle}
For the final threefold $Y$, the normal line bundle of $D$ is
\begin{equation}\label{eq:plane-normal-final}
 N_{D/Y}=\mathcal O_D\left((1-b)H+
                         \sum_i(d_i-1)E_i\right).
\end{equation}
The configuration can be enlarged by auxiliary lines, with a smooth
map of incidence schemes to the original one, so that
\[
 H^0(D,N_{D/Y})=H^1(D,N_{D/Y})=0.
\]
For such a configuration, forgetting the divisor induces an
isomorphism $\operatorname{Def}_{(Y,D)}\simeq\operatorname{Def}_Y$
over every local Artinian coefficient ring.
\end{lemma}

\begin{proof}
The two off-plane points do not alter $D$ or its normal bundle.
After the plane-point blowups the normal bundle is
$\mathcal O_D(H-\sum_iE_i)$.  Blowing up a line centre subtracts
its divisor class $H-\sum_{p_i\in\ell}E_i$ from the normal bundle.
This proves \eqref{eq:plane-normal-final}.

For each point add two auxiliary lines through it, avoiding the
other marked points and all already chosen lines.  These choices
lie in nonempty open subsets of the pencils of lines through the
points.  Then add $t$ further lines avoiding every marked point,
with distinctness required.  Their parameters lie in an open
subset of a product of dual projective planes.  The resulting
parameter scheme $X^+$ is smooth over the original incidence
scheme.  If the residue field is finite, a finite separable extension
provides as many distinct choices as needed.  All incidences of the
auxiliary lines with the original marked points are specified;
no new marked intersection points are needed.

The first additions ensure $d_i\geq2$.  The final $t$ lines
increase $b$ without changing the $d_i$.  Put
$\pi:D\to\mathbb P^2$.  Since
$\pi_*\mathcal O_D(\sum a_iE_i)=\mathcal O_{\mathbb P^2}$
for nonnegative $a_i$, formula \eqref{eq:plane-normal-final} gives
$H^0(N_{D/Y})=0$ as soon as $b\geq2$.
The canonical divisor of $D$ is $-3H+\sum_iE_i$, so Serre duality
gives
\[
 H^1(D,N_{D/Y})^*\simeq
 H^1\left(D,\mathcal O_D\left((b-4)H-
                         \sum_i(d_i-2)E_i\right)\right).
\]
For nonnegative $m_i=d_i-2$, pushforward of
$\mathcal O_D(-\sum m_iE_i)$ is the ideal of the indicated fat
points and has zero higher direct images.  Serre vanishing on
$\mathbb P^2$ kills the last displayed $H^1$ for sufficiently large
$t$.  These vanishings hold on an open neighbourhood of the chosen
point in the complete incidence parameter scheme.

For an embedded smooth divisor, each small-extension lifting
obstruction lies in $H^1(N)$ and the choices form a torsor under
$H^0(N)$.  Both groups vanish here.  Thus $D$ lifts uniquely in
every deformation of $Y$, naturally in the coefficient ring.
\end{proof}

\subsection{Recovering the complete incidence equations}

\begin{proposition}\label{prop:recover-planar-configuration}
For a configuration satisfying Lemma~\ref{lem:rigid-plane-normal-bundle},
the full deformation functor of $Y$ is naturally equivalent to the
functor of deformations of its plane, labelled points and labelled
lines inside $\mathbb P^3$, preserving exactly the specified
point--line incidences and nonincidences, modulo ambient projective
changes of coordinates reducing to the identity on the special fibre.
\end{proposition}

\begin{proof}
Starting from any deformation of $Y$, first recover its unique
lift of $D$.  Apply Lemma~\ref{lem:full-blowup-deformation-comparison}
to the last line blowup.  It recovers the preceding threefold,
its plane surface, and its last line centre contained in that
surface.  Continue in reverse order through all the line blowups.
Every recovered later line is contained in the surface $D$,
and each intervening map is an isomorphism on $D$.  Thus all
these curves descend isomorphically and remain flat.  Intersections
among them impose no extra flatness requirement: the construction
retains the curves themselves and their containment in $D$.

We reach the point blowup with all the labelled line transforms
retained inside $D$.  Recover the point centres and the ambient
threefold by the same lemma.  For each required incidence, the
strict transform of its line meets the corresponding exceptional
divisor transversely in one point.  This remains a flat intersection
over any Artinian base, by the local regular-sequence argument.
Its direct image is the corresponding point centre: the inclusion
into the exceptional divisor induces a quotient of two flat
rank-one deformations of that point, which is an isomorphism.
It is also contained in the image of the line.  The resulting
point lies scheme-theoretically on that line, including over
nonreduced coefficient rings.  A required nonincidence remains a
disjointness condition because the special-fibre intersection is
empty.  The same reasoning recovers the containment of the plane
points in the plane and the disjointness of $O,T$ from it.

Each descended line is a flat closed deformation of a line in
$\mathbb P^3$.  It is a relative line: its twist by $\mathcal O(1)$
has free rank-two global sections and no higher cohomology, and
restriction of the four ambient linear sections is surjective by
Nakayama's lemma.  The induced two linear equations define a
relative line containing the recovered curve.  Their structure
sheaves are flat and agree on the special fibre, so this inclusion
is equality.  The same argument with rank three recovers the plane
as a relative hyperplane.  A lifted point is a section, since it is
flat with special fibre a rational point.

Every deformation of $\mathbb P^3$ is isomorphic to $\mathbb P^3_R$:
$\mathcal O(1)$ lifts uniquely because $H^1(\mathcal O)=
H^2(\mathcal O)=0$, its four sections lift and form a free module,
and the resulting map to $\mathbb P^3_R$ reduces to an isomorphism.
Flatness gives an isomorphism over $R$.  Two choices of this
identification differ by a projective linear transformation.
The same lifted-section argument identifies that automorphism
group with $\operatorname{PGL}_4(R)$, including nilpotents.

Conversely, any such relative configuration can be blown up in
the prescribed order.  The centres are smooth over $R$ and the
line transforms remain Cartier in the successive plane surface,
so the result is smooth and projective over $R$.  The recovered
point--line incidences ensure that taking the strict transforms
of the lines commutes with the base change in question: locally
on a line, the ideals of its incident disjoint point sections are
invertible, and the restriction of the point blowup is the identity
blowup of these Cartier divisors.

The inverse operations in Lemma~\ref{lem:full-blowup-deformation-comparison}
show that these two constructions compose to the identity.  To
recover each line transform after the point blowup, use its image
line and its lifted incident point sections.  Their ideal on the
line is invertible, giving the unique lift of the line to the
point blowup.  At a line blowup, the plane is unchanged, so the
remaining transforms are recovered uniquely inside it.  These
arguments prove the inverse assertion for the complete labelled
configuration and for its isomorphisms.  They commute with every
coefficient-ring map.
\end{proof}

\subsection{Removing the projective coordinates}

\begin{proof}[Proof of Theorem~\ref{thm:rational-threefold-murphy}]
By scheme-theoretic Mn\"ev universality
\cite[Theorem~1.2]{LeeVakil2013}, every finite-type
$\mathbb Z$ singularity type occurs on an anchored incidence scheme
of distinct plane points and lines.  Its first four points are
\[
 [0,0,1],\quad[0,1,0],\quad[1,0,0],\quad[1,1,1].
\]
Apply Lemma~\ref{lem:rigid-plane-normal-bundle}.  The auxiliary
pencils and dual-plane opens add smooth parameters only.  Construct
$Y$ using the two additional off-plane points as specified above.

The formal quotient in Proposition~\ref{prop:recover-planar-configuration}
can be normalized over every local Artinian coefficient ring.
First send the plane to $(x_3=0)$ and its four labelled frame
points to their displayed coordinates.  A relative plane is a
direct summand and a projective frame over a local ring determines
a unique plane coordinate system, so these operations exist and
are functorial up to the residual subgroup
\[
 G=\left\{\left[\begin{matrix}I_3&v\\0&c\end{matrix}\right]
           :v\in R^3,\ c\in R^\times\right\}.
\]
It acts trivially on every point and line of the plane.
On the affine complement $x_3=1$, its action is
$u\mapsto(u+v)/c$.  If the lifted off-plane points have coordinates
$o,t\in R^3$, the first coordinate of $t-o$ is a unit because
its special value is one.  There is a unique element of $G$
sending them to
\[
 O=[0,0,0,1],\qquad T=[1,z_1,z_2,1],
\]
namely $v=-o$ and $c=(t-o)_1$.  The coordinates $z_1,z_2$
are unrestricted infinitesimal parameters.  This proves the
natural isomorphism \eqref{eq:threefold-full-formal-functor}.
All the normalizations were operations on split linear subbundles
or divisions by units; they are valid over nonreduced rings and
all mixed-characteristic Artinian bases.

An automorphism of a deformation reducing to the identity must
preserve the uniquely recovered plane and every recovered centre.
It therefore descends to a projective transformation fixing the
plane frame and both off-plane points.  The displayed normalization
shows it is the identity.  The blowup comparison lifts that identity
uniquely back to $Y$.  Applying this over the dual numbers proves
$H^0(Y,T_Y)=0$ and also proves that the isomorphism-class formal
functor is prorepresented as asserted.  Projectivity of every
deformation follows from its recovered configuration and the
projective blowup construction.

Rationality is preserved by these blowups.  At a point blowup,
the integral blowup formula for Chow motives adds
$\mathbb L\oplus\mathbb L^2$; at a rational-curve blowup in a
threefold it adds $M(\mathbb P^1)\otimes\mathbb L$, the same pair.
Starting from $M(\mathbb P^3)$ proves
\eqref{eq:threefold-integral-tate-motive}; see
\cite[Proposition~4.7]{AchingerZdanowicz2017} for the blowup formula.
Orlov's blowup decomposition \cite{Orlov1993}, in its arbitrary-base
form \cite[Theorem~C]{Khan2020}, applied to the full exceptional
collections of $\mathbb P^3$, a point and $\mathbb P^1$,
gives a full exceptional collection on $Y$.  A point centre has
codimension three and adds two objects; a curve centre has
codimension two and adds the two objects of $\mathbb P^1$.
The length is therefore $4+2a+2b$.
\end{proof}

\subsection{Arithmetic thresholds and delayed obstructions}

\begin{corollary}\label{cor:threefold-all-ramified-thresholds}
For every prime $p$ and every integer $m\geq1$, there are a finite
field $k$ of characteristic $p$ and a smooth projective rational
threefold $Y/k$, with zero infinitesimal automorphisms, a full
exceptional collection and motive
\eqref{eq:threefold-integral-tate-motive}, such that
\begin{equation}\label{eq:threefold-arithmetic-iff}
 Y\text{ has a smooth proper deformation over }R
       \quad\Longleftrightarrow\quad p^mR=0
\end{equation}
for every local Artinian ring $R$ with identified residue field $k$.
All existing deformations are projective.  Its full deformation ring is
\[
 W(k)/(p^m)[[u_1,\ldots,u_N]]
\]
for some $N$.  In particular it has a projective lift over
$W(k)/(p^m)$ and no lift over any ramified or unramified coefficient
ring in which $p^m$ is nonzero.
\end{corollary}

\begin{proof}
Apply the universality theorem to $\operatorname{Spec}\mathbb Z/(p^m)$.
At the resulting finite-field point, smooth equivalence and the
formal comparison show that the complete local deformation ring
is stably a power-series ring over $W(k)/(p^m)$.
For clarity this implies the displayed unstabilized form.  If a
complete local ring $A$ satisfies
\[
 A[[s_1,\ldots,s_r]]\simeq W(k)/(p^m)[[t_1,\ldots,t_u]]
\]
over the coefficient ring, then $p^m=0$ in $A$, the ring $A$ is
flat over $W(k)/(p^m)$ by faithfully flat descent, and $A/pA$ is
a regular complete local $k$-algebra.  Lift its regular parameters.
The resulting map $W(k)/(p^m)[[u_1,\ldots,u_N]]\to A$ is an
isomorphism: it is an isomorphism modulo $p$, and flatness proves
this successively modulo $p^j$ for $1\leq j\leq m$.
Residue-field extensions from the construction are finite and
separable, so the same argument applies after them.

A local Artinian ring with this finite residue field receives its
canonical unramified coefficient map from $W(k)$.  This can be
constructed by the formally etale lifting property of the finite
unramified extension of $\mathbb Z_p$ and then by completion.
If $p^mR=0$, this map factors through the truncated Witt ring;
sending all $u_i$ to zero supplies the desired deformation.  Any
map from the displayed complete local deformation ring into $R$
forces $p^mR=0$.  The full functor identification and projectivity
proved above give \eqref{eq:threefold-arithmetic-iff}.
\end{proof}

\begin{corollary}\label{cor:threefold-delayed-geometric-obstructions}
In every characteristic and for every $m\geq2$, a smooth projective
rational threefold with the properties of Theorem~\ref{thm:rational-threefold-murphy}
has a deformation over $k[t]/(t^m)$ with nonzero Kodaira--Spencer
class which admits no smooth proper lift to $k[t]/(t^{m+1})$.
\end{corollary}

\begin{proof}
Use the singularity type $\operatorname{Spec}k[x]/(x^m)$ and choose
the corresponding incidence source with its smooth parameters.
Its completed equicharacteristic local ring, after harmless smooth
stabilization, is $k[[x,u_1,\ldots,u_N]]/(x^m)$.  Set $x=t$ and all other parameters to
zero.  If smooth
stabilization is required, Lemma~\ref{lem:threefold-stabilized-path}
below proves directly that restriction to the original complete
local ring retains both a nonzero tangent vector and nonliftability.
The full deformation-functor identification then gives the stated
Kodaira--Spencer class.
Any extension would send $x$ to $t+at^m$ modulo $t^{m+1}$,
whose $m$th power is $t^m\ne0$.  This proves nonliftability in
every characteristic.  The comparison carries this path to a
projective deformation of the stated threefold.
\end{proof}

\begin{proposition}\label{prop:rational-dimension-three-optimal}
A smooth projective geometrically rational surface has formally
smooth geometric deformation functor, including lifting across
small mixed-characteristic extensions.  Thus dimension three is
the smallest dimension of smooth projective geometrically rational
varieties in which arbitrary obstructed deformation singularities
can occur.
\end{proposition}

\begin{proof}
After extending the field to an algebraic closure, a smooth rational
surface is connected to $\mathbb P^2$ or a Hirzebruch surface by
point blowups.  For a point blowup $f:S'\to S$, local blowup charts
give
\[
 f_*T_{S'}=\ker(T_S\to T_pS),\qquad R^1f_*T_{S'}=0.
\]
One can check the second equality on the formal neighbourhood of
the exceptional curve $E$: the restriction of $T_{S'}$ is
$\mathcal O_E(2)\oplus\mathcal O_E(-1)$, and its tensor product
with every nonnegative power of $\mathcal O_E(1)$ has zero $H^1$.
The theorem on formal functions then gives the asserted vanishing.
Since the quotient $T_pS$ is supported at a point, the Leray
sequence and the displayed kernel identify
$H^2(T_{S'})$ with $H^2(T_S)$.

The Euler sequence gives $H^2(T_{\mathbb P^2})=0$.
For a Hirzebruch surface over $\mathbb P^1$, the relative tangent
sequence and the fibrewise $\mathcal O(2)$ calculation likewise
give $H^2(T)=0$.  Therefore $H^2(S,T_S)=0$ for every smooth
geometrically rational surface, and the equality descends by field
base change.  The standard complete obstruction space for a smooth
scheme across a small coefficient extension is $H^2(T_S)$ tensored
with its kernel, so every such obstruction vanishes.  Projectivity
can also be retained, since $H^2(S,\mathcal O_S)=0$ allows an ample
line bundle to lift.  Geometrically rational curves have the same
unobstructed property.  The preceding corollary supplies the
obstructed examples in dimension three.
\end{proof}

\section{An exact incidence base and invariants of every deformation}
\label{sec:threefold-exact-base}

One additional line removes the two free parameters in
\eqref{eq:threefold-full-formal-functor}.  The modification leaves
the plane normal bundle unchanged.

\begin{theorem}\label{thm:threefold-exact-incidence-base}
Let $(X^+,x^+)$ be a pointed anchored incidence scheme for which
the plane normal bundle in
Lemma~\ref{lem:rigid-plane-normal-bundle} has vanishing $H^0$ and
$H^1$.  It may be the auxiliary enlargement constructed there,
or the original incidence scheme if those vanishings already hold.
There is a smooth projective rational threefold $Y^\dagger$ with
\begin{equation}\label{eq:threefold-exact-incidence-functor}
 \operatorname{Def}_{Y^\dagger}\simeq\widehat{X^+}_{x^+}
\end{equation}
naturally over every local Artinian coefficient ring with the
identified residue field.  Its infinitesimal automorphisms vanish,
and every deformation is projective.  The construction adds one
rational-curve blowup to the threefold of
Theorem~\ref{thm:rational-threefold-murphy}.
\end{theorem}

\begin{proof}
Use the fixed plane-frame point $P=[1,0,0,0]$, and let
$\ell_\infty=\langle P,O\rangle$ be the line containing
$O=[0,0,0,1]$ and $T=[1,0,0,1]$.  After the point blowups,
its strict transform is still a projective line.  It is disjoint
from the strict transform of the plane: originally it met that
plane transversely at $P$, and the point blowup separates the
two strict transforms.  In particular it is disjoint from every
subsequent plane-line centre.  Blow up its strict transform last
and call the result $Y^\dagger$.  This last blowup does not meet
the plane, so the plane normal bundle and its two vanishings are
unchanged.

We verify the full inverse construction.  In every deformation of
$Y^\dagger$ the plane lifts uniquely by
Lemma~\ref{lem:rigid-plane-normal-bundle}.  The last exceptional
divisor lifts uniquely by
Lemma~\ref{lem:full-blowup-deformation-comparison}.  Its contraction
recovers a deformation of $Y$ together with the complete last
curve.  This curve remains disjoint from the plane because its
special fibre is disjoint.  Hence it descends unchanged through
all the reverse plane-line blowups.  At the point blowup its
intersection with each of the exceptional divisors over $P,O,T$
is transverse and consists of one point.  The flat-intersection
and pushforward argument in
Proposition~\ref{prop:recover-planar-configuration} recovers all
three incidences scheme-theoretically over the coefficient ring.
The curve has zero higher direct images and its image is a
relative line, by the same rank-two linear-system argument used
there.  Thus the recovered configuration has a labelled line
through $P,O,T$.

Conversely, in every relative configuration with those three
incidences, the ideals of the three distinct point sections on
the line are invertible.  Its strict transform is therefore the
identity blowup of that line.  The transversality at $P$ persists
over an Artinian base, so this transform is disjoint from the
plane and from all plane-line centres.  The prescribed sequence
of blowups consequently reconstructs $Y^\dagger$.  The inverse
blowup lemma shows that these two constructions are mutually
inverse on objects and isomorphisms and commute with every
coefficient-ring map.

Normalize the plane frame and the off-plane points as in the
proof of Theorem~\ref{thm:rational-threefold-murphy}.  The points
then have coordinates
\[
 P=[1,0,0,0],\qquad O=[0,0,0,1],\qquad
 T=[1,z_1,z_2,1].
\]
There is a unique relative line through $P$ and $O$.  The
requirement that it contain $T$ is exactly $z_1=z_2=0$,
including over a nonreduced ring.  No additional parameter is
introduced by the line.  The unique residual-coordinate
normalization therefore proves
\eqref{eq:threefold-exact-incidence-functor}.  It also eliminates
all automorphisms reducing to the identity.  The reconstruction
expresses every deformation as projective blowups of
$\mathbb P^3_R$, proving the remaining statements.
\end{proof}

\subsection{The complete geometric deformation family}

For a commutative ring $R$, write $\operatorname{Perf}(R)$ for
its category of perfect complexes.  An ordered collection of
perfect complexes on an $R$-scheme is relatively exceptional
when each self-Hom complex is $R$, the reverse Hom complexes
vanish, and the collection generates its perfect category.
The following statement concerns every ordinary geometric
deformation, including those over an obstructed coefficient ring.

\begin{corollary}\label{cor:threefold-all-deformation-invariants}
Let $Y$ be any of the threefolds constructed above, using $a$
point blowups and $b$ rational-curve blowups, with the last
off-plane line included in $b$ when present.  Put
$N=4+2a+2b$.  For every smooth proper deformation $Y_R$ over a
local Artinian coefficient ring $R$, the category
$\operatorname{Perf}(Y_R)$ has a full relative exceptional
collection of length $N$.  For every additive invariant $E$
of perfect categories there is an equivalence
\begin{equation}\label{eq:threefold-entire-family-additive}
                 E(Y_R)\simeq E(R)^{\oplus N}.
\end{equation}
The decompositions can be chosen naturally in the recovered
configuration and commute with arbitrary changes of coefficient
ring.  In particular the universal additive and localizing motives,
integral nonconnective algebraic K-theory, the derived Hochschild
mixed complex, and topological Hochschild homology as a cyclotomic
spectrum have these decompositions over the same ring $R$.
The natural trace maps are preserved.
\end{corollary}

\begin{proof}
The complete reconstruction in
Proposition~\ref{prop:recover-planar-configuration} and
Theorem~\ref{thm:threefold-exact-incidence-base} expresses $Y_R$
as the prescribed sequence of blowups of $\mathbb P^3_R$.
Every point centre is $\operatorname{Spec}R$.  Every curve centre
is $\mathbb P^1_R$: its image is a relative line, the preceding
point ideals restrict to invertible ideals on it, and each
preceding plane-line blowup is the identity on the retained
plane surface.  The off-plane line, when used, is disjoint from
all the plane-line centres.  The centres and ambient schemes
are smooth over $R$, and their closed immersions are regular
of codimension three or two.  These properties persist under
every coefficient change.

The projective-bundle and regular-blowup semiorthogonal
decompositions hold over arbitrary base rings
\cite[Theorems~B and~C]{Khan2020}.  They extend Orlov's
decompositions \cite{Orlov1993} to the present relative setting.
Start with the four copies of $\operatorname{Perf}(R)$ in
$\operatorname{Perf}(\mathbb P^3_R)$.  Each point blowup adds
two copies of $\operatorname{Perf}(R)$.  Each curve blowup adds
one copy of $\operatorname{Perf}(\mathbb P^1_R)$, which has its
two-term relative exceptional collection.  Induction gives
$N$ copies and the full relative exceptional collection.
The functors are the specified pullbacks, exceptional-divisor
pushforwards and tautological twists.  Proper base change and
the regular local equations identify them after every coefficient
change, so the decomposition is compatible with that change.

Every finite semiorthogonal decomposition gives successive split
exact sequences of perfect categories.  Additivity yields
\eqref{eq:threefold-entire-family-additive}; see
\cite[Corollary~4.4]{Khan2020} and
\cite{BlumbergGepnerTabuada2013}.  Applying the same split
functors to the mixed complex and the cyclotomic spectrum gives
their asserted decompositions
\cite{Keller1998,BlumbergMandell2012}.  Naturality of the trace
transformations identifies their complete diagrams.
\end{proof}

The assertion fixes these invariants on the entire ordinary
geometric deformation functor.  The proof uses the recovered
scheme and its blowup centres; it makes no identification of
arbitrary categorical deformations with geometric deformations.

\subsection{A precise descent of delayed obstructions}

For completeness, smooth stabilization in
Corollary~\ref{cor:threefold-delayed-geometric-obstructions}
can be removed directly at the level of its nonliftable path.

\begin{lemma}\label{lem:threefold-stabilized-path}
Let $A$ be a complete Noetherian local $k$-algebra and suppose
\[
 A[[s_1,\ldots,s_r]]\simeq
              k[[x,u_1,\ldots,u_t]]/(x^m),\qquad m\geq2.
\]
Then $A$ has a local map to $k[t]/(t^m)$ with nonzero tangent
vector and no lift to $k[t]/(t^{m+1})$.
\end{lemma}

\begin{proof}
On the right-hand ring set $x=t$ and every $u_i=0$, transfer
the resulting map to the left-hand ring, and restrict it to $A$.
If that restriction lifted to $k[t]/(t^{m+1})$, lifting the
images of the finitely many $s_i$ would extend it to a lift of
the complete original map.  Such a lift would send $x$ to
$t+ct^m$, whose $m$th power is $t^m\ne0$ in the target.

The restricted tangent vector is nonzero.  Otherwise every
element of the maximal ideal of $A$ would map into $(t^2)$
modulo $t^m$.  The element corresponding to $x$ in $A[[s]]$
is nilpotent.  Every coefficient of a nilpotent power series
over a Noetherian ring is nilpotent: reduce modulo each minimal
prime and use that a power-series ring over a domain is reduced.
These coefficients belong to the maximal ideal of $A$, so the
value of that power series would be in $(t^2)$.  Its value is
$t$, a contradiction.  The argument applies also when $m=2$.
\end{proof}

Complete local rings in the same smooth singularity type become
isomorphic after power-series stabilization and the permitted
residue-field extension.  The lemma therefore supplies the
nonzero delayed path directly on the full deformation ring of
the threefold.  It requires no marked coordinates on a deformation
of the variety.

\par\Needspace{8\baselineskip}
\begin{question}[An exact deformation ring]\label{q:exact}
For a pointed finite-type scheme $(S,s)$ over $\mathbb Z$, can
one realize $\widehat{\mathcal O}_{S,s}$ itself as the common
full geometric and ordinary Artinian Morita deformation ring of
a smooth projective rational threefold over $\kappa(s)$ with
a full exceptional collection? Theorem~\ref{thm:threefold-exact-incidence-base}
eliminates the extra parameters over a suitable incidence scheme.
The question also removes the smooth variables introduced in
passing from $S$ to incidence data.
\end{question}

\section{An explicit rigid rational threefold over \texorpdfstring{$\mathbb F_2$}{F2}}
\label{sec:rigid-fano-rational-threefold}

The construction has a small instance whose full deformation ring is
exactly the residue field.  In this instance the original Fano lines
already give the required normal-bundle vanishing, so no auxiliary
plane lines or residue-field extensions are needed.

\begin{theorem}\label{thm:rigid-fano-rational-threefold}
There is a smooth projective rational threefold $Y/\mathbb F_2$
obtained by blowing up nine rational points of $\mathbb P^3$ and
then eight smooth rational curves, with
\[
 H^0(Y,T_Y)=H^1(Y,T_Y)=0,
 \qquad
 M(Y)\simeq\mathbbm1\oplus\mathbb L^{\oplus18}
                 \oplus(\mathbb L^2)^{\oplus18}\oplus\mathbb L^3.
\]
Its category of perfect complexes has a full exceptional collection
of length $38$.  The full geometric deformation functor, over all
local Artinian rings with identified residue field $\mathbb F_2$,
is prorepresented by $\mathbb F_2$.  Equivalently,
\[
 \operatorname{Def}_Y(R)=
 \begin{cases}
 \{Y\times_{\mathbb F_2}\operatorname{Spec}R\},&2R=0,\\
 \varnothing,&2R\ne0,
 \end{cases}
\]
where the first line denotes one isomorphism class compatible with
the special fibre.  In particular $Y$ is infinitesimally rigid and
has no smooth proper lift to any ramified or unramified Artinian
coefficient ring in which $2$ is nonzero.
\end{theorem}

\begin{proof}
In the plane $(x_3=0)$ take the seven points whose first three
coordinates are
\[
 e_1,\ e_2,\ e_3,\ (1,1,1),\ (1,1,0),\ (1,0,1),\ (0,1,1),
\]
and take the seven lines with incidence triples
\[
 (1,2,5),\ (1,3,6),\ (2,3,7),\ (3,4,5),\
 (2,4,6),\ (1,4,7),\ (5,6,7).
\]
Also take $O=[0,0,0,1]$, $T=[1,0,0,1]$ and the line $OP_1$,
which contains $T$.  Blow up the nine points first, then the seven
plane lines, then the strict transform of $OP_1$.  The seven plane
line transforms are disjoint, because every pair intersects at a
marked Fano point.  The last line is disjoint from the strict
transform of the plane, because its single transverse intersection
with the original plane was $P_1$.  Thus this is the off-plane-line
normalization of the preceding construction.

Let $D$ be the strict transform of the plane and let $H,E_1,\ldots,E_7$
be its standard divisor classes.  Every Fano point is on three of
the seven plane lines, so
\[
 N_{D/Y}=\mathcal O_D(-6H+2\textstyle\sum_i E_i),
 \qquad
 K_D-N_{D/Y}=3H-\textstyle\sum_i E_i.
\]
The off-plane line does not change this normal bundle.  Its
$H^0$ is zero because the hyperplane coefficient is negative.
To compute $H^1$, consider evaluation of all homogeneous cubics
at the seven points.  This map is surjective over $\mathbb F_2$.
Indeed, if $v\in\mathbb F_2^3\setminus\{0\}$ and $v_j=1$, the cubic
\[
 f_v(x_1,x_2,x_3)
    =x_j\prod_{i\ne j}\bigl(x_i+(1-v_i)x_j\bigr)
\]
takes the value one at $v$ and zero at every other nonzero binary
vector.  These seven cubics form an explicit right inverse to
evaluation.  The ideal-sheaf sequence therefore gives
$H^1(\mathbb P^2,\mathcal I_{\{P_i\}}(3))=0$.
The point-blowup pushforward and Serre duality prove
$H^1(D,N_{D/Y})=0$.  They also give $h^2(D,N_{D/Y})=10-7=3$.
Consequently $D$ lifts uniquely in every deformation of $Y$.

The full blowup reconstruction recovers all nine points and all
eight lines, with all prescribed incidences, over every Artinian
coefficient ring.  The plane frame fixes $P_1,P_2,P_3,P_4$.
The additional off-plane line and its incidences fix the residual
two parameters of $T$, so the full deformation functor is exactly
the anchored Fano incidence functor.  This also removes every
automorphism reducing to the identity.

For completeness, that anchored incidence scheme is
$\operatorname{Spec}(\mathbb Z/2)$ scheme-theoretically.  The first
and fourth lines force $P_5=[1,1,0]$, the second and fifth force
$P_6=[1,0,1]$, and the third and sixth force $P_7=[0,1,1]$.
These intersection calculations use unit minors and hold over
arbitrary coefficient rings.  Each of the first six lines is
determined by two points.  The seventh line is determined by
$P_5,P_6$, and its remaining incidence is precisely
\[
 \det[(1,1,0)\mid(1,0,1)\mid(0,1,1)]=-2=0.
\]
All required nonincidences and distinctness minors are units
after imposing $2=0$.  Thus there are no remaining coordinates
or equations beyond $2=0$.  The full functor identification proves
the existence and uniqueness assertions.  Its tangent space is
zero, so $H^1(Y,T_Y)=0$; the normalization already proves
$H^0(Y,T_Y)=0$.

Finally $a=9$ and $b=8$ in the blowup formula.  Hence the two
middle Tate multiplicities are $1+a+b=18$, and the exceptional
collection has length $4+2a+2b=38$, as asserted.
\end{proof}

\section{Geometric and Morita deformations in every characteristic}
\label{sec:geometric-morita-comparison}

Throughout this section, $k$ is a field.  A coefficient ring is a
commutative local Artinian ring $R$ with an identified residue field
$k$.  It need not contain a copy of $k$.  A small extension
$R'\twoheadrightarrow R$ has kernel $I$ annihilated by the maximal
ideal of $R'$, so $I$ is a finite-dimensional $k$-vector space.

For a smooth proper $k$-scheme $Y$, let $\operatorname{Def}^{\rm geo}_Y(R)$
be the groupoid of smooth proper $R$-schemes with identified special
fibre $Y$.  Let $\operatorname{Def}^{\rm Mor}_{\operatorname{Perf}(Y)}(R)$
be the groupoid of smooth proper $R$-linear DG categories with an
identified Morita equivalence of their derived special fibre to
$\operatorname{Perf}(Y)$.  Morphisms in the latter groupoid are Morita
equivalences, modulo invertible natural transformations, respecting
the identification.  This convention retains equivalences and
quotients their scalar natural automorphisms.  It does not impose
a chosen exceptional collection or a chosen generator on a deformation.
There is a natural functor
\begin{equation}\label{eq:geometric-morita-map}
 \operatorname{Def}^{\rm geo}_Y\longrightarrow
 \operatorname{Def}^{\rm Mor}_{\operatorname{Perf}(Y)},
 \qquad Y_R\longmapsto\operatorname{Perf}(Y_R).
\end{equation}

\subsection{Exceptional collections and the full categorical lifting problem}

\begin{lemma}\label{lem:exceptional-morita-obstructions}
Let $\mathcal C$ be a smooth proper $k$-linear DG category with a
full exceptional collection $(E_1,\ldots,E_v)$.  Over every coefficient
ring, its full Morita deformation problem has the following small
extension calculus:
\begin{enumerate}
\item the obstruction lies in $HH^3(\mathcal C)\otimes_k I$, and
vanishes exactly when a lift exists;
\item when lifts exist, their isomorphism classes with a fixed
identification of the reduction form a torsor under
$HH^2(\mathcal C)\otimes_k I$;
\item infinitesimal self-equivalences, modulo natural isomorphism,
are $HH^1(\mathcal C)\otimes_k I$.
\end{enumerate}
These groups and their actions are the intrinsic Hochschild groups.
Every exceptional object lifts uniquely up to isomorphism in every
existing deformation, and the lifted collection is full and relative
exceptional.  These assertions hold for mixed-characteristic extensions.
\end{lemma}

\begin{proof}
First consider an existing small-extension lift $\mathcal C_{R'}$ of
$\mathcal C_R$.  The obstruction to lifting a compact object $E$ of
$\mathcal C_R$ is in
$\operatorname{Ext}^2_{\mathcal C}(E_k,E_k)\otimes I$; if it vanishes,
the isomorphism classes of lifts form a torsor under the corresponding
$\operatorname{Ext}^1$ group.  One can obtain these statements by
representing $E$ by a finite cell module and a retract.  Lift its
projective graded terms and retract, and lift the differential and
module structure.  Their failure to satisfy the module identities is
a degree-two endomorphism cocycle with values in $I$.  Replacing the
lifts by an $I$-valued degree-one cochain changes this failure by its
endomorphism differential.  Since $I^2=0$, there is no quadratic
correction.  The same calculation compares two lifts and gives the
$\operatorname{Ext}^1$ torsor.  Retracts lift because idempotents lift
over nilpotent ideals.  This is also the obstruction calculus of the
object stack in \cite[Theorem~3.6 and Corollary~3.17]{ToenVaquie2007}.

For an exceptional $E_i$ both groups vanish, so $E_i$ lifts uniquely.
Its self-Hom complex is $R'$: the unit map
$R'\to\operatorname{RHom}(E_i',E_i')$ has a perfect cone with zero
special fibre and hence is a quasi-isomorphism.  The reverse Hom
complexes vanish by the same derived Nakayama argument.  Each lifted
exceptional object gives an admissible copy of $\operatorname{Perf}(R')$,
because its left and right adjoints are formed from perfect Hom
complexes.  Successive semiorthogonal projections leave a smooth proper
orthogonal category whose special fibre is zero.  For any object in
that orthogonal category its perfect endomorphism complex has zero
special fibre; derived Nakayama makes the object zero.  Thus the
lifted collection is full.  This argument starts with an arbitrary
categorical deformation and does not assume that it is geometric.

Choose an ordered strictly unital $A_\infty$ model for the full
subcategory on the lifted objects.  Its diagonal terms are exactly
$R$, concentrated in degree zero, its reverse terms are zero, and its
forward Hom terms are bounded complexes of finite free $R$-modules.
Such a model is obtained by replacing the perfect Hom complexes by
finite free complexes and transferring compositions.  Over an
Artinian local ring, unit entries in differentials can be cancelled;
the remaining graded ranks are those of a chosen minimal special-fibre
model.  The transfer uses contractions of the cancelled summands and
the ordinary signed tree formulas, with coefficients $1$ and $-1$.
It requires no division by a characteristic-dependent integer.

Put $S_R=\prod_{i=1}^v Re_i$.  The normalized $S_R$-relative bar model
uses only strictly forward nonidentity inputs.  There are at most
$v-1$ such composable inputs, so its operations and all equations in
any fixed total degree are finite.  There is no curvature component:
a zero-input operation of degree two would have to belong to a
diagonal term of degree two, and those terms are zero.  The usual
curvature problem for arbitrary DG categories
\cite{KellerLowen2009} is therefore absent here.  At first order this
also agrees with \cite[Proposition~3.12]{KellerLowen2009}, because
the characteristic action on every generating exceptional object
lands in its zero self-$\operatorname{Ext}^2$.

Lift the graded free terms and every operation to $R'$.  The failures
of the Stasheff identities form a Hochschild three-cocycle $o$ with
coefficients in $I$.  Expanding those identities one more time shows
$do=0$.  Changing the chosen operations by a total-degree-two
cochain $h$ changes $o$ by $dh$.  Thus $[o]=0$ is equivalent to a
lift, and differences between lifts are two-cocycles modulo the
coboundaries supplied by changes of the identity functor.  Lifting
functors and natural transformations gives, respectively, the
degree-one and degree-zero terms of the same normalized complex.
These are polynomial expansions of the signed bar equations;
$I^2=0$ is the only nilpotence used in the calculation.  In particular,
the calculation applies when $R'$ and $R$ have different characteristics.

The relative normalized complex computes intrinsic Hochschild
cohomology.  Indeed $S_k=k^v$ is separable, with separability element
$\sum_i e_i\otimes e_i$, and the relative bar resolution contracts
the additional absolute degeneracies.  Its tensor length is bounded
by the number of objects, and its terms are built from the actual
forward perfect complexes.  The same bar resolution proves smoothness
of every lifted model.  Properness follows from its perfect Hom
complexes.  Thus the lifts just constructed remain smooth and proper.

Finally, uniqueness of the lifted exceptional objects identifies
Morita equivalences reducing to a specified one with equivalences of
these directed models, modulo their natural transformations.  It
therefore introduces no extra marked deformation condition.  This
proves all three assertions with the stated groupoid convention.
Degree-zero Hochschild classes describe natural automorphisms; they
do not identify additional isomorphism classes after the stated
quotient.  Scalar units lift across every small extension.
\end{proof}

\subsection{The geometric obstruction inside Hochschild cohomology}

For a smooth proper scheme $Y/k$, write
\[
 HH^n(Y)=\operatorname{Ext}^n_{Y\times_kY}
                  (\mathcal O_\Delta,\mathcal O_\Delta).
\]
This is the Hochschild cohomology of $\operatorname{Perf}(Y)$.
The diagonal is a regular immersion, so its local Koszul resolution
gives, in every characteristic,
\[
 \mathcal E xt^q_{Y\times Y}
       (\mathcal O_\Delta,\mathcal O_\Delta)
       =\bigwedge^q T_Y.
\]
Consequently there is a local-to-global spectral sequence
\begin{equation}\label{eq:diagonal-ext-spectral-sequence}
 E_2^{p,q}=H^p(Y,\bigwedge^qT_Y)\Longrightarrow HH^{p+q}(Y).
\end{equation}
No splitting of this spectral sequence is assumed.

\begin{lemma}\label{lem:geometric-obstruction-edge}
Let $Y/k$ be a smooth proper threefold.  Suppose
\begin{equation}\label{eq:geometricity-vanishings}
 H^i(Y,\mathcal O_Y)=0\quad(i=1,2,3),\qquad
 H^0(Y,\bigwedge^2T_Y)=0.
\end{equation}
Then the natural geometric-to-categorical maps give
\[
 HH^1(Y)=H^0(Y,T_Y),\qquad HH^2(Y)=H^1(Y,T_Y),
\]
and a canonical injection
\begin{equation}\label{eq:geometric-obstruction-injection}
             \iota:H^2(Y,T_Y)\hookrightarrow HH^3(Y).
\end{equation}
For every small coefficient extension, the image under $\iota\otimes I$
of the geometric lifting obstruction is exactly the categorical
lifting obstruction.  The tangent and self-equivalence actions agree
under the two displayed identifications.
\end{lemma}

\begin{proof}
The spectral-sequence assertions follow in low total degrees.
The only term contributing to total degree one is $E_2^{0,1}$.
In total degree two only $E_2^{1,1}$ remains.  For $E_2^{2,1}$
the sole possible incoming differential is from $E_2^{0,2}$,
which is zero; its only possible outgoing differential is to
$E_2^{4,0}$, which is zero because $Y$ is a threefold.
The next filtration term in total degree three is a subquotient
of $H^3(Y,\mathcal O_Y)=0$.  Thus $E_\infty^{2,1}$ is an actual
subspace of $HH^3(Y)$, giving \eqref{eq:geometric-obstruction-injection}.

We spell out compatibility with obstructions because it is stronger
than a comparison of tangent dimensions.  Take a finite affine open
cover, closed under the nonempty intersections used in its \v Cech
nerve.  For a deformation $Y_R$, lift its smooth affine coordinate
algebras to smooth commutative $R'$-algebras.  Lift their restriction
homomorphisms along the small extension.  Local smoothness supplies
both lifts.  The restrictions need not compose: for three comparable
opens, write
\[
 d_{ijk}=f'_{jk}f'_{ij}-f'_{ik}.
\]
This difference takes values in $I$.  Since both terms are algebra
homomorphisms with the same reduction and $I^2=0$, it is a derivation
along the reduced restriction.  On four opens the associativity of
composition says that the $d_{ijk}$ form the usual \v Cech
two-cocycle of $T_Y\otimes I$.  Its class is the geometric obstruction;
changing the restriction lifts changes it by a \v Cech coboundary.
Equivalently one may use local trivializations on intersections and
the defect of their gluing isomorphisms.  These two descriptions are
identified by restriction to the same affine nerve.

Use the full \v Cech--bar, or Gerstenhaber--Schack, resolution of this
diagram.  Multiplication cochains have bidegree $(0,q)$, restriction
cochains have bidegree $(1,q)$, and triple-overlap cochains have
bidegree $(2,q)$.  The local algebras and the lifted restriction maps
are associative and multiplicative, so their only degree-three
failure is the component $(2,1)$ equal to $d$.  There is no
$(0,3)$ local associator or $(1,2)$ multiplicativity defect.

The sign can be fixed directly.  In the diagram category, write
$m(b,a)=b f_{jk}(a)$ for composable arrows with $a\in A_j$ and
$b\in A_k$.  For $c\in A_l$, choose the associator convention
$m(c,m(b,a))-m(m(c,b),a)$.  The lifted associator is then exactly
\begin{equation}\label{eq:cech-associator-comparison}
 c f'_{kl}(b)\bigl(f'_{kl}f'_{jk}-f'_{jl}\bigr)(a).
\end{equation}
Thus the actual failure, with coefficient one, is the image of the
derivation cocycle in the bar resolution. For example, on
the dual numbers let $r_a,r_b,r_c$ scale the generator $x$ by
$a,b,c$ on the three edges. With the other two inputs equal to $1$,
the associator is $(r_ar_b-r_c)(x)=(ab-c)x$.  Reversing both obstruction
conventions reverses both signs and has no effect on the assertion.

The \v Cech--bar resolution computes the derived endomorphisms of
the diagonal, and its filtration by nerve degree is
\eqref{eq:diagonal-ext-spectral-sequence}.  One obtains this comparison
by resolving the diagonal on every affine intersection by its bar
resolution and taking the \v Cech total complex.  The comparison with
the diagram model and with the intrinsic Hochschild complex is
\cite[Theorem~7.8.1 and Corollary~7.8.2]{LowenVanDenBergh2005}.
The comparison uses the same multiplication and restriction maps;
formula \eqref{eq:cech-associator-comparison} therefore also compares
their lifting failures.  Passing to a category of perfect modules,
or to its full generating exceptional subcategory, takes this
diagonal resolution to the corresponding bar resolution of the
identity bimodule.  Hence its obstruction is the intrinsic one
in Lemma~\ref{lem:exceptional-morita-obstructions}.

The image of $d$ lies in filtration degree two and has associated
graded class $[d]$ with coefficient one.  Since the next filtration
term is zero, this image is precisely $\iota([d])$.  Applying the
same calculation to a difference of two restriction systems gives
the tangent identification in degree two; applying it to a change
of local trivializations gives the self-equivalence identification
in degree one.  All formulas use coefficients $0$, $1$ and $-1$.
Only the special-fibre bar complex is tensored with $I$, so the
argument does not assume a section $k\to R'$ or equality of the
characteristics of the coefficient rings.
\end{proof}

\begin{theorem}[Every categorical deformation is geometric]
\label{thm:all-characteristic-geometric-morita}
Let $Y/k$ be a smooth proper threefold with a full exceptional
collection.  Suppose
\[
 H^i(Y,\mathcal O_Y)=0\ (i=1,2,3),\qquad
 H^0(Y,T_Y)=H^0(Y,\bigwedge^2T_Y)=0.
\]
Then \eqref{eq:geometric-morita-map} is an equivalence of the stated
groupoids over every local Artinian coefficient ring.  In particular,
the full isomorphism-class geometric and smooth proper Morita
deformation functors are naturally isomorphic, with exactly the same
complete local representing ring whenever either is prorepresented.
This includes arbitrary ramified and mixed-characteristic rings.
\end{theorem}

\begin{proof}
Induct on the length of the coefficient ring and consider a small
extension $R'\twoheadrightarrow R$.  Let a categorical deformation
over $R'$ be given.  By induction its reduction is
$\operatorname{Perf}(Y_R)$ for a geometric deformation $Y_R$.
Its categorical obstruction to lifting is zero.  By
Lemma~\ref{lem:geometric-obstruction-edge}, the geometric obstruction
has zero image under the injective map $\iota\otimes I$, so it is
zero and $Y_R$ has a geometric lift $Y_{R'}^0$.

The given categorical lift and $\operatorname{Perf}(Y_{R'}^0)$
differ by an element of $HH^2(Y)\otimes I$.  The tangent
identification $H^1(Y,T_Y)\simeq HH^2(Y)$ changes $Y_{R'}^0$
by the unique geometric lift class that removes this difference.
This proves essential surjectivity.  The same torsor comparison
proves uniqueness of geometric lift classes with a specified
reduction identification.

To remove that auxiliary identification, compare self-equivalences
of the reduction.  Their infinitesimal group is $HH^1(Y)$, which
equals $H^0(Y,T_Y)=0$.  By induction every self-equivalence respecting
the special-fibre identity is naturally isomorphic to the identity.
The same holds for geometric automorphisms.  Consequently the
torsor comparison gives full faithfulness with the groupoid convention
at the start of the section.  Scalar natural automorphisms belong
to the discarded two-morphism level; their units lift and they do
not alter the comparison of one-morphism classes.  Every Artinian
ring is reached by a sequence of small extensions, completing the
induction and its naturality.
\end{proof}

\subsection{Removing bivectors without changing the singularity type}

\begin{lemma}\label{lem:point-blowups-kill-bivectors}
Let $Y/k$ be a smooth projective threefold and $V$ a nonempty open
subset.  After a finite separable field extension when necessary,
there are at most $h^0(Y,\bigwedge^2T_Y)$ distinct points of $V$
whose blowup $\widetilde Y$ satisfies
$H^0(\widetilde Y,\bigwedge^2T_{\widetilde Y})=0$.
The map from the full deformation functor of $\widetilde Y$ to
that of $Y$ is the functor of deforming those points, and is formally
smooth of relative dimension three times their number.
\end{lemma}

\begin{proof}
For $f:\operatorname{Bl}_pY\to Y$, a global bivector on the blowup
pushes forward on $Y\setminus\{p\}$ and extends uniquely across $p$
because $\bigwedge^2T_Y$ is locally free and $Y$ is normal.  This
pushforward is injective.  Along the exceptional divisor, the image
of $df$ is the radial line in $T_pY$.  Hence $\bigwedge^2df$ is zero
there, and the pushed-forward bivector vanishes at $p$.

Choose points successively so that evaluation strictly decreases
the remaining subspace of global sections.  A nonzero section is
nonzero on a nonempty open, which meets $V$.  At most the displayed
number of points is required.  They can be chosen over a finite
separable extension: a nonempty open in a smooth variety has a
point over the separable closure, and finitely many such points
are defined over one finite separable extension.  The preceding
injectivity and vanishing force every bivector on the final blowup
to be zero.

The exceptional divisor of a point blowup is $\mathbb P^2$ with
normal bundle $\mathcal O(-1)$, whose cohomology vanishes in every
degree.  It therefore lifts uniquely in every deformation.  The
full inverse-blowup construction recovers the original deformation
and its labelled point.  Repeating it gives precisely the full
deformation functor of $Y$ with the selected points.  Sections of a
smooth threefold lift across every small extension, with a
three-dimensional tangent choice per point.  The forgetful map
is therefore formally smooth of relative dimension three times
the number of points.  The same argument works over mixed-characteristic
coefficient rings.
\end{proof}

For the rational threefolds obtained by successive point and curve
blowups of $\mathbb P^3$, pushforward injects global bivectors into
$H^0(\mathbb P^3,\bigwedge^2T_{\mathbb P^3})$.  The latter space
has dimension $45$ in every characteristic: use
$\bigwedge^2T_{\mathbb P^3}=\Omega^1_{\mathbb P^3}(4)$ and the
Euler sequence, obtaining $4\binom63-\binom74=80-35=45$.
Thus at most $45$ additional point blowups suffice, independently
of the singularity being realized.

\begin{theorem}[Full geometric and categorical Murphy universality]
\label{thm:rational-threefold-categorical-universality}
Every singularity type of finite type over $\mathbb Z$ occurs
simultaneously in the full geometric deformation space of a smooth
projective rational threefold $Y$ and in the full smooth proper
Morita deformation space of $\operatorname{Perf}(Y)$, with a natural
isomorphism of the two deformation functors over all Artinian
coefficient rings.

The threefolds have no infinitesimal automorphisms or global
bivectors, have integral Tate Chow motives, and admit full exceptional
collections.  In every existing categorical deformation, the
collection is relative exceptional and full.  If its length is $N$,
every additive or localizing invariant satisfies
\[
                   E(\mathcal C_R)\simeq E(R)^{\oplus N},
\]
compatibly with coefficient change and natural transformations.
This includes integral nonconnective K-theory, the full Hochschild
mixed complex and the cyclotomic spectrum.

For every prime $p$ and $m\geq1$, one can choose a finite residue
field $k$ so that both full deformation functors have representing
ring
\[
                         W(k)/(p^m)[[u_1,\ldots,u_s]].
\]
Thus a smooth proper categorical lift over an Artinian ring $R$
exists exactly when $p^mR=0$.  In every characteristic, nonzero
first-order geometric and categorical classes can have their first
obstruction at any prescribed order, and neither geometric nor
arbitrary smooth proper categorical lifts can remove that obstruction.
\end{theorem}

\begin{proof}
Start with the full rational-threefold incidence realization.
Choose the additional points off its recovered plane and all
previous centres, and apply Lemma~\ref{lem:point-blowups-kill-bivectors}.
The complete geometric base acquires only formal smooth variables.
The full exceptional collection persists under the point blowups,
and $H^{>0}(\mathcal O)=0$ persists under all these smooth blowups.
Global vector fields inject under pushforward and hence remain zero.
Theorem~\ref{thm:all-characteristic-geometric-morita} identifies the
entire geometric and categorical deformation functors.

Every categorical deformation therefore has the relative exceptional
collection of its corresponding reconstructed geometric deformation.
Alternatively this follows directly from
Lemma~\ref{lem:exceptional-morita-obstructions}.  Its semiorthogonal
decomposition proves the invariant formula over the same coefficient
ring, including all natural comparison maps.  The arithmetic and
delayed-obstruction statements follow from the already identified
incidence base, since adjoining smooth parameters changes neither
the threshold $p^mR=0$ nor the prescribed nonliftable paths and their
nonzero tangent classes.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[The full obstruction space]\label{q:obstructions}
Over a field of characteristic zero, can every singularity type
in Theorem~\ref{main:categorical-threefold-universality} be
realized with the natural inclusion
$H^2(Y,T_Y)\to HH^3(\operatorname{Perf}(Y))$ an isomorphism?
For these rational threefolds the additional Hochschild summands
are $H^1(Y,\bigwedge^2T_Y)$ and $H^0(Y,-K_Y)$.
The comparison on ordinary Artinian rings controls the actual
lifting obstructions. Can both of these extra spaces be made
to vanish?
\end{question}

\section{A rigid rational threefold with no categorical lift}
\label{sec:rigid-categorical-fano}

Adding one determined line to the rigid Fano construction removes
all global bivectors and identifies its entire categorical deformation
problem with its geometric one.

\begin{lemma}\label{lem:bivectors-blowup-local}
Let $f:\widetilde Y\to Y$ be the blowup of a smooth threefold along
a smooth point or a smooth curve.  A global bivector on $\widetilde Y$
pushes forward injectively to a global bivector on $Y$.
\begin{enumerate}
\item At a point centre, its constant term is zero.  If
$\alpha=\iota_\beta(dz_1\wedge dz_2\wedge dz_3)$ is its corresponding
one-form in local smooth coordinates and
$\alpha_1=\sum_{i,j}m_{ij}z_j\,dz_i$ is its linear term, then
\[
                 m_{ii}=0,\qquad m_{ij}+m_{ji}=0.
\]
These conditions are also sufficient for regularity on the point
blowup.
\item At a curve centre, its restriction to that curve is zero.
\end{enumerate}
Both assertions hold in characteristic two as stated.
\end{lemma}

\begin{proof}
Push forward on the dense isomorphism locus and extend across the
codimension-at-least-two centre using the locally free tangent
exterior power.  This gives the claimed injection.

At a point write
\[
 \beta=b_{12}\partial_1\wedge\partial_2+
       b_{13}\partial_1\wedge\partial_3+
       b_{23}\partial_2\wedge\partial_3.
\]
In the blowup chart $(z_1,z_2,z_3)=(u,uv,uw)$, its coefficients are
\[
 \frac{b_{12}(u,uv,uw)}u,\quad
 \frac{b_{13}(u,uv,uw)}u,\quad
 \frac{w b_{12}(u,uv,uw)-v b_{13}(u,uv,uw)
                    +b_{23}(u,uv,uw)}{u^2}.
\]
Together with the other two charts, regularity first forces all
constant coefficients to vanish.  Its linear condition is
\[
           z_3(b_{12})_1-z_2(b_{13})_1+z_1(b_{23})_1=0.
\]
Since
$\alpha=b_{23}dz_1-b_{13}dz_2+b_{12}dz_3$, this is exactly
$\sum_i z_i(\alpha_1)_i=0$, giving the displayed alternating-matrix
conditions.  Terms of order at least two have enough factors of $u$
in every chart, so they impose no further condition.  This argument
uses polynomial coefficients without dividing by two.

At a point of a curve centre, the image of $df$ along an exceptional
normal direction is the sum of the tangent line to the curve and
that normal line.  The image of $\bigwedge^2df$ is therefore the
one-dimensional space generated by their wedge.  Intersecting these
spaces over the normal directions gives zero.  Since the pushforward
bivector has the same value for every point of that exceptional
fibre, its value must be zero.  Two independent normal directions suffice over any field.
\end{proof}

\begin{theorem}\label{thm:rigid-categorical-fano}
There is a smooth projective rational threefold $Z/\mathbb F_2$
obtained by blowing up nine rational points of $\mathbb P^3$ and
then nine smooth rational curves, such that
\[
 H^0(Z,T_Z)=H^1(Z,T_Z)=H^0(Z,\bigwedge^2T_Z)=0.
\]
It has integral Chow motive
\[
 M(Z)=\mathbf1\oplus\mathbb L^{\oplus19}
           \oplus(\mathbb L^2)^{\oplus19}\oplus\mathbb L^3
\]
and a full exceptional collection of length $40$.

Both its full geometric deformation functor and the full smooth
proper Morita deformation functor of $\operatorname{Perf}(Z)$ are
prorepresented by $\mathbb F_2$.  Thus, for every local Artinian
ring $R$ with identified residue field $\mathbb F_2$,
\[
 \operatorname{Def}^{\rm geo}_Z(R)=
 \operatorname{Def}^{\rm Mor}_{\operatorname{Perf}(Z)}(R)=
 \begin{cases}
  \{\text{one isomorphism class}\},&2R=0,\\
  \varnothing,&2R\ne0.
 \end{cases}
\]
In the first case the classes are the constant geometric and
categorical deformations.  In particular
$HH^1(Z)=HH^2(Z)=0$, while the lifting obstruction across
$\mathbb Z/4\twoheadrightarrow\mathbb F_2$ is a nonzero class in
$HH^3(Z)$.  It cannot be removed by an arbitrary smooth proper
categorical deformation.
\end{theorem}

\begin{proof}
Use homogeneous coordinates $(x_0,x_1,x_2,x_3)$.  In the plane
$x_3=0$ take
\[
 \begin{gathered}
 P_1=e_0,\quad P_2=e_1,\quad P_3=e_2,\quad P_4=(1,1,1,0),\\
 P_5=(1,1,0,0),\quad P_6=(1,0,1,0),\quad P_7=(0,1,1,0).
 \end{gathered}
\]
with the seven Fano lines.  Take also
$O=(0,0,0,1)$ and $T=(1,0,0,1)$.
Blow up these nine points, followed by the seven Fano lines and
the two off-plane lines $OP_1$ and $OP_2$.
The two off-plane line transforms are disjoint because their
intersection $O$ has already been blown up.  They are disjoint
from the strict plane because their transverse intersections
$P_1$ and $P_2$ have already been blown up.  All the centres are
therefore smooth rational curves as asserted.

The first eight line blowups give the rigid Fano threefold with
full deformation ring $\mathbb F_2$.  The additional line $OP_2$
has normal bundle $\mathcal O(-1)\oplus\mathcal O(-1)$ there.
Indeed a line in $\mathbb P^3$ starts with normal bundle
$\mathcal O(1)^{\oplus2}$, and blowing up each of its two marked
points twists that bundle by the corresponding negative point
divisor.  All other blowup centres are disjoint from its strict
transform.  Its $H^0$ and $H^1$ therefore vanish, so it lifts
uniquely in every deformation of the first threefold.  The full
inverse-blowup construction identifies deformations of the enlarged
threefold with those of this pair.  It introduces no new parameter
or equation.  Equivalently, the recovered line is the uniquely
determined line through the two recovered points $O$ and $P_2$.
Thus the enlarged threefold still has full geometric deformation
ring $\mathbb F_2$, and has $H^0(T)=H^1(T)=0$.

It remains to prove that the extra line kills every global
bivector.  Push such a bivector successively to $\mathbb P^3$.
The canonical vector-bundle identity
\[
           \bigwedge^2T_{\mathbb P^3}=\Omega^1_{\mathbb P^3}(4)
\]
identifies it with a homogeneous one-form
$\alpha=\sum_{i=0}^3f_i\,dx_i$, where the $f_i$ are cubics and
\begin{equation}\label{eq:fano-euler-cubic}
                         \sum_i x_i f_i=0.
\end{equation}
This is the kernel description in the Euler sequence; it holds
integrally and requires no antisymmetrization denominator.

By the curve part of Lemma~\ref{lem:bivectors-blowup-local}, the
section vanishes identically on each Fano line.  On the original
plane, each cubic $f_i$ is therefore divisible by all seven
distinct line equations.  Since their product has degree seven,
that restriction is zero.  Write $f_i=x_3g_i$, with $g_i$ quadratic.

At each of the seven Fano points, choose a projective affine chart
and take $x_3$ as one of its local parameters.  The linear term of
the resulting one-form is $x_3$ times its vector of values $g_i(P)$.
The alternating-matrix condition in the point part of the lemma
forces all its affine components to vanish.  Equation
\eqref{eq:fano-euler-cubic}, after dividing by $x_3$, also forces
the remaining homogeneous component to vanish.  Thus each $g_i$
vanishes at all seven nonzero binary vectors in the plane.
A homogeneous quadratic in three variables with those seven
zero values is zero: evaluation at the three coordinate vectors
kills its square coefficients, and evaluation at their three
pairwise sums kills its cross coefficients.  Hence
$g_i=x_3h_i$, where the $h_i$ are linear.

Equation \eqref{eq:fano-euler-cubic} now says
$\sum_i x_ih_i=0$.  Consequently $(h_i)=A(x_i)$ for an alternating
$4$ by $4$ matrix $A$; in characteristic two this means a symmetric
matrix with zero diagonal.  Vanishing at $O$ kills its fourth
column.  Vanishing at $T=e_0+e_3$ then kills its first column.
The only possible form is
\[
                \alpha=c x_3^2(x_2\,dx_1+x_1\,dx_2).
\]
Its restriction to $OP_2$, parametrized by
$(x_0,x_1,x_2,x_3)=(0,a,0,b)$, has coefficient
$c a b^2$ in its second transverse component.  The section must
vanish on this entire line, so $c=0$.  Thus the pushed-forward
bivector, and hence the original bivector, is zero.

All higher structure-sheaf cohomology vanishes for these rational
blowups.  The full exceptional collection follows from the point
and curve blowup decompositions.  We may therefore apply
Theorem~\ref{thm:all-characteristic-geometric-morita}, obtaining
the exact categorical deformation functor.  Its degree-one and
degree-two Hochschild groups have the stated values.  Since a
categorical lift to $\mathbb Z/4$ does not exist, the complete
obstruction calculus makes its $HH^3$ obstruction nonzero.
Finally the blowup counts give $1+9+9=19$ middle Tate summands
and $4+2\cdot9+2\cdot9=40$ exceptional objects.
\end{proof}

\begin{remark}[The effect of the ninth line]
Put $S=\mathbb F_2[x_0,x_1,x_2,x_3]$. The Euler map
$S_3^{\oplus 4}\to S_4$, $(f_i)\mapsto\sum x_i f_i$, is onto since
every quartic monomial has a linear factor. Its kernel has dimension
$4\cdot20-35=45$. On this kernel, each point imposes nine equations
(three values, three diagonal entries and three symmetric sums).
Each line imposes sixteen, by taking the four coefficients of each
binary cubic. We restrict polynomials, since evaluation at the three
rational points of a line would lose a coefficient.
\[
\begin{array}{lrrr}
\toprule
\text{Centres} & \text{Equations} & \text{Rank} & \text{Nullity}\\
\midrule
 9\text{ points and }8\text{ lines} & 209 &44&1\\
 \text{The same centres and }OP_2 &225&45&0\\
\bottomrule
\end{array}
\]
Indeed, the form $x_3^2(x_2\,dx_1+x_1\,dx_2)$ satisfies all the first
row's conditions. Its transverse coefficient $ab^2$ on $OP_2$
accounts for the increase in rank.
\end{remark}

Kapovich and Koll\'ar realize every finitely presented group as
the link group of an isolated normal threefold singularity
\cite[Theorem~1]{KapovichKollar2014}. We will put this singularity
on the common deformation base. The next calculation makes the
number of extra point centres independent of the input group.
\section{Bivectors and nine point blow-ups}
\label{sec:gaussian-nine-points}

Write $V=k^4$, and put $Q=H^0(\mathbb P(V),\mathcal O(2))$.
The standard identification
$\bigwedge^2T_{\mathbb P^3}=\Omega^1_{\mathbb P^3}(4)$ identifies a
bivector with a homogeneous one-form
$\sum_{i=0}^3 F_i\,dx_i$, where $\deg F_i=3$ and
$\sum_i x_iF_i=0$.  The Gaussian map is
\begin{equation}\label{eq:quadratic-gaussian-map}
 \Gamma:\bigwedge^2 Q\longrightarrow
 H^0(\mathbb P^3,\Omega^1(4)),\qquad
 f\wedge g\longmapsto f\,dg-g\,df.
\end{equation}
The following calculation will also give an exact bound for the additional
point blow-ups in the geometric--categorical comparison.

\begin{lemma}\label{lem:integral-quadratic-gaussian}
Over $\mathbb Z$, both modules in \eqref{eq:quadratic-gaussian-map}
are free of rank $45$.  In monomial bases for the source and integral
Euler-kernel bases for the target, the determinant of $\Gamma$ is
$\pm2^{20}$.  In particular, $\Gamma$ is an isomorphism over every
field of characteristic different from two.
\end{lemma}
\begin{proof}
The integral Euler sequence identifies the target with the kernel of
\[
 \mathbb Z[x_0,x_1,x_2,x_3]_3^{\oplus4}
 \xrightarrow{(F_i)\mapsto\sum x_iF_i}
 \mathbb Z[x_0,x_1,x_2,x_3]_4.
\]
This map is split surjective on monomials.  For each degree-four
multidegree $u$, its kernel block has rank $|\operatorname{supp}u|-1$;
a basis is obtained by subtracting one chosen coordinate from each of
the other coordinates in that block.  The source block consists of
unordered pairs of distinct quadratic monomials with exponent vectors
$a,b$ such that $a+b=u$.  Its Gaussian image has coefficient vector
$b-a$ in the target block.

The possible unordered exponent types are $(4)$, $(3,1)$, $(2,2)$,
$(2,1,1)$ and $(1,1,1,1)$.  Type $(4)$ contributes no source or
target.  The twelve blocks of type $(3,1)$ have determinant $\pm1$.
The six blocks of type $(2,2)$ have determinant $\pm2$.
For type $(2,1,1)$, the two pairs
$x_i^2\wedge x_jx_k$ and $x_ix_j\wedge x_ix_k$ have coefficient
vectors $(-2,1,1)$ and $(0,-1,1)$, so each of its twelve blocks
has determinant $\pm2$.  Finally the three partitions of four
distinct variables into two quadratic monomials give a three-by-three
block of determinant $\pm4$.  Multiplying these determinants gives
$2^{6+12+2}=2^{20}$, up to sign.
\end{proof}

\begin{lemma}[The local point condition]\label{lem:point-bivector-first-jet}
Let $p$ be a smooth point of a threefold over any field.  In regular
coordinates $z_1,z_2,z_3$ centred at $p$, use the local volume form to
write a bivector as $\alpha=\sum_i a_i(z)\,dz_i$.
It lifts to the blow-up at $p$ if and only if
\[
 a_i(0)=0,\qquad
 \frac{\partial a_i}{\partial z_i}(0)=0,\qquad
 \frac{\partial a_i}{\partial z_j}(0)+
 \frac{\partial a_j}{\partial z_i}(0)=0\quad(i\ne j).
\]
Thus the linear coefficient matrix of $\alpha$ must be alternating,
with the diagonal-zero condition included in characteristic two.
Terms of order at least two impose no further conditions.
\end{lemma}
\begin{proof}
On the blow-up chart $z_1=u,z_2=uv,z_3=uw$, put
$\alpha=a_1dz_1+a_2dz_2+a_3dz_3$ and identify the corresponding
bivector coefficients with $(a_3,-a_2,a_1)$.  Apply the second exterior
power of the inverse Jacobian of this chart to these coefficients.
Every denominator divides $u^2$.  The coefficients of $u^{-2}$ and
$u^{-1}$ in this expression, and in the two charts with the other
coordinate as pivot, vanish exactly when the displayed nine linear
conditions hold on the constant and linear terms.  For completeness,
the linear part is $a_i=c_i+\sum_j m_{ij}z_j$: the conditions are
$c_i=0$, $m_{ii}=0$, and $m_{ij}+m_{ji}=0$.  Substituting these
relations removes every pole in all three charts.  A term in the
square of the maximal ideal acquires a factor $u^2$ after the chart
substitution and therefore has no pole.  This proves necessity and
sufficiency over the integers, hence in every characteristic.
\end{proof}

\begin{theorem}[Bivectors on point blow-ups of projective three-space]
\label{thm:point-blowup-gaussian-formula}
Suppose $\operatorname{char}k\ne2$.  Let $Z$ be a finite set of
distinct $k$-rational points of $\mathbb P^3_k$, and let
$\pi:X=\operatorname{Bl}_Z\mathbb P^3\to\mathbb P^3$.
Under the natural injective pushforward on global bivectors,
\begin{equation}\label{eq:exact-point-bivectors}
 H^0(X,\bigwedge^2T_X)
 =\Gamma\!\left(\bigwedge^2 H^0(\mathbb P^3,\mathcal I_Z(2))\right).
\end{equation}
In particular, if $h=h^0(\mathcal I_Z(2))$, then
$h^0(X,\bigwedge^2T_X)=\binom h2$.
\end{theorem}
\begin{proof}
A bivector on $X$ restricts to one on $\mathbb P^3\setminus Z$.
Since $\bigwedge^2T_{\mathbb P^3}$ is locally free and the complement
has codimension three, it extends uniquely to $\mathbb P^3$.
This gives the indicated injection.  By
Lemma~\ref{lem:integral-quadratic-gaussian}, write its image uniquely
as $\Gamma(\eta)$.

First take $Z=\{p\}$, and choose coordinates with $p=(1:0:0:0)$.
Let $\ell:Q\to k$ be evaluation at this representative of $p$, and
write $Q=kx_0^2\oplus\ker\ell$.  There is a unique decomposition
\[
 \eta=x_0^2\wedge q+\eta_0,
 \qquad q\in\ker\ell,\quad\eta_0\in\bigwedge^2\ker\ell.
\]
On the affine chart $x_0=1$, every summand $f\,dg-g\,df$ of
$\Gamma(\eta_0)$ has zero constant term and alternating linear
coefficient matrix, since $f(p)=g(p)=0$.  It therefore lifts by
Lemma~\ref{lem:point-bivector-first-jet}.
The other summand is $dq$.  Its constant term is the linear part
of $q$, and its linear coefficient matrix is the Hessian of the
quadratic part of $q$.  The local condition first kills the linear
part.  Because two is invertible, a symmetric Hessian which has zero
diagonal and opposite off-diagonal entries must be zero, so the
quadratic part also vanishes.  Together with $q(p)=0$, this gives
$q=0$.  Thus the point condition is exactly
$\eta\in\bigwedge^2\ker\ell$.

For several distinct points these are independent local lifting
conditions.  If $\ell_p$ denotes evaluation at $p$, elementary linear
algebra gives
\[
 \bigcap_{p\in Z}\bigwedge^2\ker\ell_p
 =\bigwedge^2\!\left(\bigcap_{p\in Z}\ker\ell_p\right).
\]
Indeed membership on the left is equivalent to the vanishing of
every contraction $\iota_{\ell_p}\eta$; after choosing a basis of the
span of the $\ell_p$, these equations remove every exterior basis
vector involving a coordinate outside their common kernel.
Their common kernel is $H^0(\mathcal I_Z(2))$, proving the formula.
\end{proof}

\begin{corollary}[The optimal number of point blow-ups]
\label{cor:nine-points-optimal}
In characteristic different from two, nine points imposing nine
independent conditions on quadrics kill every global bivector on
their blow-up of $\mathbb P^3$.  Every blow-up at at most eight
distinct rational points has a nonzero global bivector.

Nine points with the required independence can be chosen in any
specified nonempty open subset after a finite separable extension
of the ground field.  Over an infinite field, they can be chosen
over that field.  Consequently, for any iterated blow-up of
$\mathbb P^3$ at points and smooth curves, nine additional point
blow-ups away from the previous centres suffice to kill all global
bivectors.  These additional points contribute $27$ smooth
parameters to the full geometric deformation functor.
\end{corollary}
\begin{proof}
The first two assertions follow from
\eqref{eq:exact-point-bivectors}: nine independent evaluations leave
a one-dimensional space of quadrics, whereas at most eight leave
a space of dimension at least two.

One explicit independent set consists of the four coordinate points
and the five points $e_i+e_j$ with
$(i,j)=(0,1),(0,2),(0,3),(1,2),(1,3)$.
Their quadratic evaluation matrix has rank nine over every field;
its kernel is spanned by $x_2x_3$.  A general projective linear
transformation puts all nine points in a prescribed nonempty open
subset.  This is a nonempty open condition on $\operatorname{PGL}_4$,
so it has a rational point over every infinite field, and a point
over a finite separable extension for a finite field.

A global bivector on the earlier iterated blow-up pushes injectively
to $\mathbb P^3$ by restriction across the complement of the original
centres, which has codimension at least two.  At the nine new points
the morphism is an isomorphism, so their local conditions force the
pushed bivector to be zero.  Finally the deformation equivalence for
point blow-ups identifies the new deformation functor with that of
the original threefold together with nine labelled distinct points.
Forgetting these points is smooth of relative dimension $3\cdot9$.
\end{proof}

\begin{remark}
The optimality assertion concerns point blow-ups of projective
three-space.  A preceding collection of curve blow-ups can already
kill some or all bivectors.
\end{remark}

\subsection{Nine points in characteristic two}

The Gaussian determinant vanishes in characteristic two. The missing
test is interpolation for the differentials of quartics.

\begin{theorem}[Sharp point bound in characteristic two]\label{biv:two}
Let $k$ have characteristic two. Nine general geometric points of
$\mathbb P^3$ kill all global bivectors on blowing up, and eight
points never suffice. A killing configuration of nine distinct
$k$-points exists if and only if $k\ne\mathbb F_2$. Over
$\mathbb F_2$ even blowing up all fifteen rational points leaves
a space of dimension four, but five rational points and two closed
points of degree two suffice.

More precisely, if the quadrics through a finite reduced set $Z$
of geometric points have dimension at most one, the lifted
bivectors are exactly
\[
 \{\,dH:H\text{ homogeneous of degree four},\
                      dH(p)=0\text{ for all }p\in Z\,\}.
\]
For arbitrary $Z$ the vanishing of this space of quartic
differentials is necessary and sufficient to kill all bivectors.
\end{theorem}
\begin{proof}
For a horizontal cubic one-form $\alpha=\sum_i F_i\,dx_i$ put
\[
 B_\alpha(v,w)=\sum_{i,j}w_iw_j\,\partial_jF_i(v).
\]
This form of bidegree $(2,2)$ is symmetric in $v,w$ and vanishes
on the diagonal. Indeed the Koszul relations on the coordinates
write $\alpha$ as a sum of $q(x)(x_i\,dx_j+x_j\,dx_i)$ for
quadrics $q$. Each term gives
\[
 (q(v+w)-q(v)-q(w))(v_iw_j+v_jw_i).
\]
At a point $[v]$ the lifting conditions of
Lemma~\ref{lem:point-bivector-first-jet} are
$\alpha(v)=0$ and $B_\alpha(v,w)=0$ for every $w$.
To see this take $v=e_0$. The affine test uses $w_0=0$,
and the product formula makes the value unchanged on adding
a multiple of $v$ to $w$.

If $h^0(\mathcal I_Z(2))\le1$, symmetry forces $B_\alpha$ to be
zero or a scalar multiple of $q(v)q(w)$ for the unique quadric
up to scale. The diagonal forces zero. In a multidegree $u$
of total degree four write the coefficients of $\alpha$ as
$c_i x^{u-e_i}$ for $u_i>0$. Comparing $w_i^2$ in $B_\alpha$
gives $c_i=0$ for even $u_i$, and comparing $w_iw_j$ makes
all $c_i$ at odd indices equal. Thus the block is a multiple
of $d(x^u)$. Conversely every quartic differential is horizontal
and has $B_\alpha=0$. These differentials span a space of
dimension $35-10=25$, since the kernel consists of the ten
even monomials. Each point imposes at most three conditions
on this space, proving the lower bound.

If two independent quadrics $f,g$ vanish on $Z$, the differential
$d(fg)$ vanishes there. If it is identically zero, $fg$ is a square
over the algebraic closure. Unique factorization and independence
then force $f,g$ to be squares of independent linear forms $l,m$,
up to scalars. The mixed quadric $lm$ also vanishes on $Z$,
and $d(l^3m)$ is nonzero and vanishes on $Z$. This proves the
criterion for arbitrary $Z$ by base change.

Here are explicit interpolation minors. Use the four coordinate
points. This eliminates the twelve monomials $x_i^3x_j$, $i\ne j$,
leaving the thirteen quartic monomials with support of size at
least three. Add the following five points, with $t\ne0,1$:
\[
\begin{pmatrix}
 1&1&1&1\\1&t+1&0&t\\1&t&1&t\\0&1&1&t+1\\1&0&1&1
\end{pmatrix}.
\]
The five mixed quadratic columns $x_ix_j$ with $i<j$, omitting
$x_0x_1$, have determinant $t(t+1)$. On the thirteen remaining
quartics take derivatives with indices $0,1,2$ in each of the
first four rows and index $0$ in the last. Their determinant is
$t^7(t+1)^8$. For clarity, both this calculation and the one
below can be made by the following expansion. For a row $(p,i)$
and column $u$ use $a_{(p,i),u}=(u_i\bmod2)p^{u-e_i}$, with
zero for $u_i=0$. Starting at $D(\varnothing)=1$, compute
\[
 D(J)=\sum_{u\in J} a_{|J|,u}D(J\setminus\{u\})
\]
for the first $|J|$ rows. There are no signs in characteristic
two. The nonzero minors give the asserted open set.

Over $\mathbb F_2$ take all rational points. They lie on no
quadric. At $e_i+e_j$, the derivative with index $k$ distinct
from $i,j$ equates the coefficients of $x_i^2x_jx_k$ and
$x_j^2x_ix_k$. Hence each triple contributes one common coefficient.
The derivative with index $3$ at $e_0+e_1+e_2$ kills the remaining
coefficient of $x_0x_1x_2x_3$. All four differentials
\[
 d\big(x_ix_jx_k(x_i+x_j+x_k)\big),\qquad i<j<k,
\]
vanish at every binary vector. This gives dimension four.

Finally take $t^2+t+1=0$ and replace the five extra rows by
\[
\begin{pmatrix}
1&0&1&1\\0&1&1&t\\0&1&1&t+1\\1&1&t&0\\1&1&t+1&0
\end{pmatrix}.
\]
Omitting $x_0x_3$ gives quadratic determinant $1$. The derivative
lists $012,012,01,013,03$ give determinant $t+1$.
The rows are Frobenius-stable and descend as the asserted
finite \'etale centre.
\end{proof}

Over an infinite field the open condition may again be combined
with avoidance of earlier centres. The same pushforward and
deformation argument as in Corollary~\ref{cor:nine-points-optimal}
gives nine additional points and $27$ smooth parameters in
characteristic two, after finite separable extension if necessary.

\par\Needspace{8\baselineskip}
\begin{question}[Rigid obstructions at every prime]\label{q:rigidity}
For each prime $p$, does there exist a smooth projective rational
threefold over $\mathbb F_p$ with both full deformation rings
equal to $\mathbb F_p$ and a full exceptional collection of
length $O(\log p)$, with an absolute implied constant?
Theorem~\ref{thm:rigid-categorical-fano} gives length forty at
two. The point bound above kills bivectors at the cost of free
parameters. A rigid construction must simultaneously constrain
the centres that impose the arithmetic relation $p=0$.
\end{question}

\section{Effective topology of the common deformation space}
\label{sec:effective-threefold-topology}

For a normal pointed complex algebraic germ $(S,s)$, write
$\pi_1^{\rm reg}(S,s)$ for the fundamental group of the regular
locus in a sufficiently small representative.  Compatible local
semialgebraic triviality makes this group independent of the
sufficiently small representative.  If $s$ is singular, the whole
singular locus is removed.  This convention is necessary when the
germ has a positive-dimensional singular locus.

\begin{lemma}[Smooth factors and algebraic miniversal germs]
\label{lem:stable-regular-group-and-etale}
The homotopy type of the local regular locus is unchanged by adjoining
a smooth complex factor.  Isomorphic completions of pointed
finite-type complex schemes have isomorphic analytic germs.
Consequently, the local regular-locus group of an algebraic
miniversal germ for a prorepresentable deformation functor is
independent of the chosen algebraic miniversal germ.
\end{lemma}
\begin{proof}
For a sufficiently small product representative,
\[
 (S\times\Delta^d)_{\rm reg}=S_{\rm reg}\times\Delta^d.
\]
Contracting the polydisc gives the claimed homotopy equivalence.
Compatible local triviality identifies these product representatives
with the stable local homotopy type.  For the second assertion,
Artin approximation gives a common elementary \(\acute e\)tale
neighbourhood for the two pointed schemes
\cite[Lemma~37.39.2, Tag~0CAV]{StacksProject}.  Over $\mathbb C$,
these \(\acute e\)tale maps are local analytic isomorphisms.
Two algebraic miniversal germs for the indicated functor have
isomorphic completed local rings, so the last assertion follows.
\end{proof}

\begin{lemma}[Rational marked group realizations]
\label{lem:rational-marked-local-groups}
Every finitely presented group $G$ occurs as the link group of an
isolated normal three-dimensional algebraic singularity $(Z,0)$
defined over $\mathbb Q$, with $0$ a rational point.  The germ may
be taken singular even when $G$ is trivial.
\end{lemma}
\begin{proof}
Kapovich--Koll\'ar prove the link-group realization and normality in
\cite[Theorem~1 and \S6]{KapovichKollar2014}; their \S3.6 records
definition over $\mathbb Q$.  We give the marked-point detail needed
for effectivity.  Their construction starts from a geometrically
connected projective simple-normal-crossing variety over $\mathbb Q$.
The general hyperplane sections and point blow-ups in their proof
can be performed over $\mathbb Q$: general sections can have rational
coefficients, and a closed point can be blown up together with all
its conjugates.  Choose disjoint closed sets in the smooth loci of
each component orbit, and perform the subsequent hyperplane blow-ups
in the exceptional projective spaces over the residue fields.  After
extension to $\mathbb C$, this supplies precisely the pairs of curves
required in their Theorem~37(5).  The resulting surface $E$ is
projective, geometrically reduced and geometrically connected.

Koll\'ar's algebraic construction places $E$ as a Cartier divisor
in a variety normal near $E$, with ample conormal bundle
\cite[Proposition~4 and Theorem~8]{Kollar2011Contraction}.
Take a normal projective compactification of a neighbourhood of $E$.
The algebraic contraction criterion contracts $E$ to one point in
a normal algebraic space over $\mathbb Q$.  For example,
\cite[Proposition~2.2]{Schroer2019Contractions} applies with Dedekind
base $\mathbb Q[t]$ and the entire compactification in its closed
fibre $t=0$; that criterion does not require flatness over the
Dedekind base.  The contraction is an isomorphism off $E$ and
has $\mathcal O_X=r_*\mathcal O_Y$.
Since $H^0(E,\mathcal O_E)=\mathbb Q$, the residue field of its
image embeds in $\mathbb Q$ and is therefore $\mathbb Q$.
An \(\acute e\)tale Nisnevich covering by a scheme preserves this
residue field \cite[Theorem~1.2, or Proposition~2.7(2)]{DeshmukhHall2026}.
An affine neighbourhood of the lifted point gives a rational pointed
scheme germ; its complex analytic germ is unchanged.
For the trivial group, a three-dimensional ordinary double point
supplies a singular realization if needed.
\end{proof}

The adjective ``rational'' in the next theorem describes the
threefold and its field of definition.  The singularities of its
deformation space are unrestricted; no rational-singularity
hypothesis is imposed on the source germ in
Lemma~\ref{lem:rational-marked-local-groups}.

\begin{theorem}[Arbitrary groups in geometric and categorical deformation spaces]
\label{thm:arbitrary-groups-threefold-deformations}
For every finitely presented group $G$, there is a smooth projective
rational threefold $Y/\mathbb Q$ with a full exceptional collection,
integral Tate Chow motive, and
\[
 H^0(Y,T_Y)=H^0(Y,\bigwedge^2T_Y)=0,
\]
with the following properties.  The full geometric deformation
functor of $Y$ and the full ordinary Artinian Morita deformation
functor of $\operatorname{Perf}(Y)$ have a common algebraic
miniversal pointed germ $(D,d)$ over $\mathbb Q$.  After extension
to $\mathbb C$, there is an analytic germ isomorphism
\begin{equation}\label{eq:threefold-deformation-analytic-product}
 (D,d)^{\rm an}\simeq (Z,0)^{\rm an}\times(\mathbb C^a,0),
\end{equation}
where $(Z,0)$ is an isolated normal three-dimensional singularity
with link group $G$.  Hence $D$ is normal near $d$, its singular
locus is smooth of codimension three there, and
\[
 \pi_1^{\rm reg}(D_{\mathbb C},d)=G.
\]
The local group is consequently an invariant of the common full
deformation germ.  Every ordinary Artinian categorical deformation
has a full relative exceptional collection, so every additive or
localizing invariant of that deformed category is a finite direct
sum of the invariant of its coefficient ring.
\end{theorem}
\begin{proof}
Apply the explicit scheme-theoretic incidence construction of
Lee--Vakil to the rational germ in
Lemma~\ref{lem:rational-marked-local-groups}.  Their proof supplies
an actual smooth pointed morphism $(X,x)\to(Z,0)$ with $x$ rational:
$X$ is open in a scheme with coordinates consisting of the source
coordinates and auxiliary coordinates, subject only to the original
source equations \cite[\S2.1]{LeeVakil2013}.
Over the infinite field $\mathbb Q$, all the required open choices
can be made rational.

Use the added plane lines, off-plane points and off-plane line of
Theorem~\ref{thm:threefold-exact-incidence-base}.  All extra choices
are smooth parameters over the incidence scheme.  The inverse
blow-up argument identifies the completed full geometric deformation
functor with the completion of this explicit enlarged parameter
scheme.  Add nine distinct points away from the previous centres,
chosen as in Corollary~\ref{cor:nine-points-optimal}, and blow them up.
The family allows all their positions to vary, so this step adds
$27$ smooth parameters.  A projective transformation is used only
to choose their initial positions, and imposes no relation on their
subsequent deformations.

The resulting parameter scheme $D$ still has an actual smooth
morphism to $Z$, and its completion prorepresents the full geometric
deformation problem.  All stated cohomology vanishings hold, so
Theorem~\ref{thm:all-characteristic-geometric-morita} identifies that
problem with the full categorical deformation problem.
The actual smooth morphism gives
\eqref{eq:threefold-deformation-analytic-product} by the analytic
local form of a smooth morphism.  Normality, the description of the
singular locus and the group assertion follow from this product and
Lemma~\ref{lem:stable-regular-group-and-etale}.
The exceptional collection and integral Chow motive follow from
the point and curve blow-up formulas.  The assertion throughout
every categorical Artinian deformation follows from the lifting
and fullness statement of
Lemma~\ref{lem:exceptional-morita-obstructions}.
\end{proof}

\subsection{An effective construction}

\begin{lemma}\label{lem:compute-local-regular-group}
There is an algorithm which takes rational polynomial equations
for a pointed normal complex algebraic germ with rational marked
point and returns a finite simplicial complex homotopy equivalent
to its local regular locus, together with a presentation of its
fundamental group.
\end{lemma}
\begin{proof}
Translate the point to zero and compute the reduced singular locus
$T$ by polynomial-ideal algorithms.  If the marked point is regular,
the local representative is contractible.  Otherwise use real and
imaginary coordinates and write $\rho(z)=\|z\|^2$.
Compatible semialgebraic local triviality gives a positive rational
$\epsilon$ and a semialgebraic homeomorphism of pairs
\[
 (S\cap\{0<\rho\le\epsilon\},T\cap\{0<\rho\le\epsilon\})
 \simeq (0,\epsilon]\times(L_\epsilon,L_\epsilon\cap T)
\]
commuting with $\rho$, where $L_\epsilon=S\cap\{\rho=\epsilon\}$
\cite{Hardt1980,Basu2008Arrangements}.  There is an effective search
for such data.  Enumerate rational $\epsilon$ and finite graph
formulas with real-algebraic coefficients.  Real quantifier
elimination decides whether a candidate is a bijection, is
continuous with continuous inverse, commutes with $\rho$, and
respects $T$.  Continuity is expressed by its usual first-order
epsilon--delta formula.  Existence of a formula with real
coefficients implies existence with real-algebraic coefficients by
real-closed-field transfer applied to its finitely many parameters.
Thus this search terminates.

Likewise, compatible semialgebraic triangulation and quantifier
elimination find a finite simplicial pair $(K,A)$ together with a
homeomorphism to $(L_\epsilon,L_\epsilon\cap T)$
\cite[\S\S5.7--5.8 and Chapter~14]{BasuPollackRoy2006}.
The complement $|K|\setminus|A|$ deformation retracts onto the full
subcomplex of $\operatorname{sd}K$ spanned by barycentres of simplices
outside $A$: discard and renormalize the barycentric coordinates
belonging to $\operatorname{sd}A$, and use linear interpolation for
the deformation.  This is the requested finite homotopy model.
Normality ensures connectedness.  Edge generators outside a
spanning tree and triangle relations give a group presentation.
All arithmetic and all tests used above are algorithmic.
\end{proof}

\begin{theorem}[Total computable realization]
\label{thm:effective-threefold-group-realization}
There is a total computable procedure which takes a finite group
presentation and outputs rational projective equations for a
threefold $Y$, its finite point-and-curve blow-up description, an
explicit finite-type algebraic miniversal chart $(D,d)$ and family,
and a finite simplicial model for its local regular locus, satisfying
Theorem~\ref{thm:arbitrary-groups-threefold-deformations} for the
presented group.  No bound on the running time or output size is
asserted.
\end{theorem}
\begin{proof}
First enumerate finite rational polynomial systems vanishing at
the origin.  Retain their reduced three-dimensional germs which
are singular, normal and have isolated singularity at zero.
These conditions are decidable by polynomial-ideal and free-resolution
algorithms.  More explicitly, with isolated singularity every
nonmaximal localization is regular; Serre's normality criterion
therefore reduces to depth at least two at the maximal ideal.
A finite free resolution over the ambient polynomial ring, tensored
with the residue field, computes local projective dimension and
hence depth by the Auslander--Buchsbaum formula.

For every retained germ compute its group presentation by
Lemma~\ref{lem:compute-local-regular-group}.  Dovetail these
computations with enumerations of finite Tietze derivations from
each computed presentation to the input presentation.  Isomorphism
of finite presentations is recursively enumerable by such
derivations; no decision procedure for group isomorphism is used.
Lemma~\ref{lem:rational-marked-local-groups} guarantees that one
search eventually succeeds.  Thus the search returns a rational
marked isolated normal source with the required group.

The remaining geometric steps are effective.  The Lee--Vakil
construction replaces finite arithmetic expressions by explicit
point-line incidence coordinates and equations.  Its auxiliary
choices lie in nonempty rational opens of affine spaces and can be
found by enumerating rational points and testing the finitely many
required nonvanishing conditions.  The extra pencil lines through
each marked point are found the same way.  To obtain the required
normal-bundle vanishing, add free lines avoiding all marked points.
Their number increases the degree of the relevant fat-point
interpolation problem while leaving its prescribed multiplicities
fixed.  Compute its whole jet matrix after each increase and stop
when it is surjective; Serre vanishing guarantees termination.

The off-plane normalization uses explicit rational points and a
line.  Nine additional point centres are obtained by enumerating
rational projective transformations of the explicit independent
configuration in Corollary~\ref{cor:nine-points-optimal}, until all
centres avoid the previous centres and retained plane.  They then
vary freely in their open configuration space.  Every blow-up is
computed by its Rees algebra; elimination gives projective equations
and the relative family over the explicit incidence chart.
The full inverse construction already proves that this chart is
miniversal, so no search for an unknown versal base is required.
Finally apply Lemma~\ref{lem:compute-local-regular-group} to this
chart to obtain the requested finite complex.
\end{proof}

\begin{theorem}[Undecidable topology of deformation spaces]
\label{thm:undecidable-threefold-deformation-topology}
Even for the rational threefolds of
Theorem~\ref{thm:arbitrary-groups-threefold-deformations}, with their
full exceptional collections, integral Tate motives and explicit
algebraic miniversal charts supplied, there is no algorithm deciding
either of the following questions:
\begin{enumerate}
\item Is the local regular locus of the full geometric deformation
space simply connected?
\item Does that local regular locus admit a connected finite-sheeted
covering of degree greater than one?
\end{enumerate}
The same statements hold for the full ordinary Artinian Morita
deformation space of the derived category.
Moreover, there is a single fixed such threefold and a fixed finite
simplicial model of its local regular deformation locus for which
null-homotopy of based edge loops is undecidable.
\end{theorem}
\begin{proof}
Apply the total computable realization to arbitrary finite group
presentations.  A decision procedure for the first question would
decide triviality of finitely presented groups, contradicting the
Adian--Rabin theorem \cite{Rabin1958}; see also
\cite[\S3.1]{BridsonWilton2015}.  Connected finite coverings of a
connected manifold correspond to finite-index subgroups of its
fundamental group.  A proper finite-index subgroup exists if and
only if there is a nontrivial finite quotient, by passage to the
normal core.  The second proposed decision procedure would thus
contradict \cite[Theorem~A]{BridsonWilton2015}.
Every instance returned by the reduction satisfies all the stated
geometric and categorical promises.

For the final assertion choose one finitely presented group with
unsolvable word problem \cite{Boone1959}, realize it once, and use
the finite simplicial model returned by the construction.  Its edge
loops encode words in a finite presentation of that fixed group;
null-homotopy is exactly the word problem.  The threefold, its
deformation germ and the finite model remain fixed while the loop
varies.  Equality of the geometric and categorical germs gives the
categorical assertions as well.
\end{proof}

\begin{remark}[Scope of the topology]
These results concern the regular locus of the deformation space.
The constructed projective threefold itself is rational and has
the Tate motive supplied by the blow-up formulas.  In
\eqref{eq:threefold-deformation-analytic-product}, the omitted
singular set is $\{0\}\times\mathbb C^a$.  The topology of the
germ with only its marked point removed is a different invariant.
The finite covers in the theorem are covers of the local complex
manifold; no assertion about extending them to a global algebraic
cover of an arbitrary representative is required.
\end{remark}

\section{Local systems and the absence of a computable rank bound}
\label{sec:undecidable-linear-monodromy}

We use the total computable realization of
Theorem~\ref{thm:effective-threefold-group-realization}.
Its output includes a rational smooth projective threefold $Y$,
an actual algebraic miniversal chart $(D,d)$ for its full geometric
and ordinary Artinian Morita deformation problems, and a finite
simplicial complex $K$ homotopy equivalent to the local regular
locus of $D_{\mathbb C}$.  The following results concern local
systems on this regular deformation locus.  In particular, the
threefold $Y$ itself retains the rationality, exceptional collection
and Tate motive established above.

For a field $F$, a rank-$r$ $F$-local system on a connected space
with fundamental group $G$ has monodromy
$\rho:G\to\operatorname{GL}_r(F)$.
It is \emph{nontrivial} if $\rho(G)\ne\{I\}$, it \emph{detects}
a based loop $w$ if $\rho(w)\ne I$, and it is \emph{faithful}
if $\rho$ is injective.  These definitions do not depend on a
choice of frame for the fibre.  A unitary local system has
monodromy in $U(r)$.

\begin{lemma}[Finite quotients and matrix monodromy]
\label{lem:finite-quotients-matrix-detection}
Let $G$ be a finitely generated group and $g\in G$.  The following
conditions are equivalent:
\begin{enumerate}
\item $g$ has nontrivial image in a finite quotient of $G$;
\item some finite-dimensional representation of $G$ over some
field detects $g$;
\item for every field $F$, some finite-dimensional permutation
representation over $F$ detects $g$;
\item some finite-dimensional unitary representation detects $g$.
\end{enumerate}
In characteristic zero these conditions are also equivalent to
the existence, in some dimension $r$, of a representation with
$\operatorname{tr}(\rho(g))\ne r$.  Such a trace witness can be
chosen to be a rational permutation representation.

The same equivalences hold with ``detects $g$'' replaced throughout
by ``is nontrivial''.
\end{lemma}
\begin{proof}
We recall the complete reduction argument behind Malcev's residual
finiteness theorem \cite{Malcev1940}.
Let $\Gamma\le\operatorname{GL}_r(F)$ be finitely generated, and
let $h\in\Gamma\setminus\{I\}$.  Let $R\subset F$ be the ring
generated by the entries of fixed generators of $\Gamma$ and their
inverses.  It is a finitely generated integral $\mathbb Z$-algebra.
Choose a nonzero entry $a$ of $h-I$.  A maximal-ideal quotient of
$R[a^{-1}]$ is a finite field.

For completeness, a field which is finitely generated as a
$\mathbb Z$-algebra must have positive characteristic and be finite.
In positive characteristic this is Zariski's lemma over the prime
field.  In characteristic zero, the same lemma after adjoining
$\mathbb Q$ would make it a number field.  Its finitely many ring
generators are integral over $\mathbb Z[1/N]$ for some integer $N$,
so the field would be integral over $\mathbb Z[1/N]$.  A subring
over which a field is integral is a field, which contradicts the
choice of $\mathbb Z[1/N]$.
Reduction modulo the chosen maximal ideal therefore maps $\Gamma$
to a finite general linear group and keeps $h$ nonidentity, because
$a$ is invertible.  Thus every finitely generated linear group over
every field is residually finite.

Apply this to $\rho(G)$ to deduce (1) from (2).  A finite quotient
$Q$ in which $g$ survives acts faithfully by permutation on its
underlying set.  Its regular permutation matrices detect $g$ over
every field, including fields whose characteristic divides $|Q|$.
Over $\mathbb C$ these matrices are unitary.  This proves the stated
equivalences.  If $g$ is nonidentity in $Q$, its regular permutation
has no fixed points, so its trace is zero.  In characteristic zero
this differs from its dimension $|Q|$, giving the trace assertion.
The trace inequality itself implies detection, so its converse
follows as well.  Finally a representation is nontrivial exactly
when at least one member of a finite generating set is detected.
\end{proof}

\begin{lemma}[Decision in a prescribed rank]
\label{lem:fixed-rank-monodromy-decision}
There is an algorithm which, given a finite group presentation,
a word $w$ and an integer $r\ge1$, decides whether $w$ is detected
by a representation into $\operatorname{GL}_r(\mathbb C)$.
It also decides whether there is any nontrivial representation of
that rank, and whether some rank-$r$ representation satisfies
$\operatorname{tr}(\rho(w))\ne r$.

The same fixed-rank decisions hold over $\overline{\mathbb Q}$,
over every $\overline{\mathbb F}_p$, and for unitary complex
representations.  No fixed-rank rational-point decision is used.
\end{lemma}
\begin{proof}
For a presentation $G=\langle x_1,\ldots,x_s\mid R_1,\ldots,R_t\rangle$,
introduce two $r$-by-$r$ matrices of variables $X_i,Y_i$ for each
generator.  Impose all entries of
\[
 X_iY_i-I=0,\qquad Y_iX_i-I=0,\qquad R_j(X,Y)-I=0.
\]
These are explicit polynomial equations with integer coefficients.
The matrix $W=w(X,Y)$ is polynomial in the same variables.
For each pair $(a,b)$, adjoining a variable $z$ and the equation
\[
                   z\,(W_{ab}-\delta_{ab})-1=0
\]
tests the existence of a representation for which that entry of
$W-I$ is nonzero.  A Gr\"obner-basis computation decides whether
the resulting ideal is proper.  The Nullstellensatz makes the
finite disjunction of these tests exactly the desired complex
decision.  Testing generator words gives the nontriviality
decision.  Replacing the displayed equation by
$z(\operatorname{tr}W-r)-1=0$ gives trace detection.

Every proper finite-type $\mathbb Q$-algebra has a closed point
over a finite extension of $\mathbb Q$, so the same answer holds
over $\overline{\mathbb Q}$.  In characteristic $p$, perform the
identical ideal calculations over $\mathbb F_p$.
For unitary representations, write the matrix entries in real and
imaginary parts, impose $X_i^*X_i=I$, and use $Y_i=X_i^*$.
Detection is the polynomial inequality
\[
                 \sum_{a,b}|W_{ab}-\delta_{ab}|^2>0.
\]
Real quantifier elimination decides its consistency with the
relations.  The nontriviality and trace variants are finite
disjunctions of the same sort.  These algorithms operate on the
whole finite system of matrix equations; injectivity of $\rho$
is a different condition and is not included in the tests.
\end{proof}

\begin{theorem}[Undecidable existence of local systems in all ranks]
\label{thm:all-rank-local-systems-undecidable}
For the rational threefolds produced by the effective realization,
there is no algorithm deciding whether the local regular locus of
their full geometric deformation space has a nontrivial
finite-dimensional complex local system.  This remains undecidable
with the actual algebraic miniversal chart, its family and a finite
simplicial model supplied.

The same conclusion holds for local systems over any fixed field,
including $\mathbb Q$ and every finite field, and for complex
unitary local systems.  All these unrestricted-rank existence
questions have the same answer on every instance.  They also
apply to the full ordinary Artinian Morita deformation space.

No computable function of the supplied finite input description
bounds the least rank of a nontrivial local system whenever one
exists, for any of these fixed coefficient fields or for unitary
local systems.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:effective-threefold-group-realization} gives a total
computable realization of an arbitrary finite group presentation
as the fundamental group of the stated regular locus.
Lemma~\ref{lem:finite-quotients-matrix-detection} identifies each
unrestricted-rank existence question with existence of a nontrivial
finite quotient.  Undecidability is therefore
\cite[Theorem~A]{BridsonWilton2015} transferred by this total map.
That paper already explicitly records the group-theoretic
unrestricted-field linear-representation consequence; the present
conclusion places it in the full intrinsic deformation spaces.

Suppose a computable rank bound existed for a fixed field $F$.
If $F$ has characteristic zero, any rank-$r$ representation over
$F$ gives a solution to the same integer matrix equations over
an algebraically closed characteristic-zero field.  Their ideal
is proper over $\mathbb Q$, so there is also a solution over
$\overline{\mathbb Q}$.  In positive characteristic $p$, the same
argument gives a solution over $\overline{\mathbb F}_p$.
Compute the proposed bound and apply
Lemma~\ref{lem:fixed-rank-monodromy-decision} through that rank in
the appropriate algebraic closure.  A positive answer gives a
finite quotient by Lemma~\ref{lem:finite-quotients-matrix-detection},
and hence a nontrivial representation over $F$.  If a nontrivial
$F$-representation exists, the bound ensures that one of these
tests succeeds.  This would decide the impossible existence
question.  For a proposed unitary bound the same argument uses
the complex tests, or the unitary tests directly.
\end{proof}

\begin{theorem}[One fixed deformation germ has no computable detection rank]
\label{thm:fixed-threefold-monodromy-undecidable}
There is one smooth projective rational threefold $Y_*/\mathbb Q$,
one actual algebraic chart for its common full geometric and
ordinary Artinian Morita deformation germ, and one fixed finite
based simplicial model $K_*$ of its local regular locus, for which
the following problem is undecidable:
\[
 \text{given a based edge loop $\gamma$ in $K_*$, does some
 finite-dimensional local system detect $\gamma$?}
\]
This assertion holds for every fixed coefficient field and for
unitary complex local systems.  It also holds for detection by
the trace of complex or rational monodromy.

For each prescribed complex rank, detection is decidable.  There
is no computable function of the edge length of $\gamma$ which
bounds the least detecting rank on the loops which are detectable.
The same absence of a bound holds for every fixed coefficient
field, for unitary detection, and for trace detection in
characteristic zero.

The threefold has a full exceptional collection and an integral
Tate Chow motive.  Every existing ordinary Artinian categorical
deformation retains a full relative collection and the corresponding
base-invariant decomposition of every additive or localizing
invariant.
\end{theorem}
\begin{proof}
By \cite[Theorem~2.1]{BridsonWilton2015}, interpreting Slobodskoi's
construction, there is a fixed finitely presented group
$G_*=\langle A\mid R\rangle$ for which the set of words with
nontrivial image in some finite quotient is recursively enumerable
and is not recursive.  Realize $G_*$ once by
Theorem~\ref{thm:effective-threefold-group-realization}, obtaining
$Y_*$, its chart and $K_*$.  Choose edge loops in $K_*$ representing
the fixed generators $A$.  Substituting these edge words converts
every input word into an edge loop by a fixed effective rule.
To make this rule explicit, enumerate finite Tietze derivations
between the spanning-tree presentation of $K_*$ and the input
presentation of $G_*$.  The proved group isomorphism guarantees
termination, and the resulting substitutions give the required
edge words.

For any field, the loop is detected by some representation if and
only if its group element survives a finite quotient, by
Lemma~\ref{lem:finite-quotients-matrix-detection}.  That lemma also
supplies a rational permutation trace witness whenever it is
detected.  The claimed undecidability therefore follows from
the fixed-group theorem, while
Lemma~\ref{lem:fixed-rank-monodromy-decision} proves each fixed-rank
complex decision.

If a computable function $b(n)$ bounded the least detecting rank
for loops of edge length $n$, the fixed-rank tests through $b(n)$
would decide detection for every input loop.  For any fixed field
use the corresponding algebraic-closure tests as in the preceding
proof.  For a proposed trace bound use the trace tests, and for a
unitary bound use the unitary tests.  Each possibility contradicts
the undecidability just proved.
The inherited geometric and categorical properties follow from
the full realization theorem and apply to this fixed example.
\end{proof}

\begin{theorem}[Faithful monodromy is undecidable at every fixed rank]
\label{thm:faithful-local-system-fixed-rank}
Fix an integer $r\ge1$ and a field $F$.  On the same effective
class of rational-threefold deformation germs, there is no
algorithm deciding the existence of a faithful rank-$r$
$F$-local system on the local regular locus.  The conclusion also
holds for faithful rank-$r$ unitary local systems and when the
rank is allowed to vary.
\end{theorem}
\begin{proof}
Choose a finitely presented group $B$ with an unsolvable word
problem.  It cannot be residually finite: for a finitely presented
residually finite group, dovetailing derivations of $w=1$ with
enumeration of finite quotients detecting $w$ decides the word
problem.  By the residual finiteness argument in
Lemma~\ref{lem:finite-quotients-matrix-detection}, $B$ consequently
cannot embed in a finite-dimensional linear group over any field.

The effective Adian--Rabin construction takes a word $w$ in $B$
to a finite presentation of a group $B_w$ such that
\[
 w=1\text{ in }B\ \Longrightarrow\ B_w=1,
 \qquad
 w\ne1\text{ in }B\ \Longrightarrow\ B\hookrightarrow B_w.
\]
This is the precise trivial-or-embedding construction in
\cite[\S3.1]{BridsonWilton2015}, originating in
\cite{Rabin1958}.  Thus $B_w$ has a faithful rank-$r$
$F$-representation exactly when $w=1$ in $B$: the trivial group
embeds, while a group containing $B$ cannot embed in any linear
group.  The identical dichotomy applies to unitary representations
and to unrestricted rank.  Apply the total threefold realization
to the finite presentation of $B_w$.  A decision for faithful
monodromy on its regular deformation locus would decide the word
problem of $B$, giving the contradiction.
\end{proof}

\begin{remark}[Coefficient and quantifier scope]
The finite-rank elimination argument is over an algebraically closed
field with effective prime-field arithmetic, or over the reals for
unitary constraints.  The unrestricted-rank statements over
$\mathbb Q$ use rational permutation witnesses and do not require
a procedure for rational points on arbitrary finite-type schemes.
In positive characteristic the trace of a regular permutation can
equal its dimension even for nonidentity permutations; the
all-field conclusions therefore concern matrix detection, while
the trace conclusions above are in characteristic zero.
Faithfulness involves every element of the presented group, which
is why the fixed-rank nontriviality tests do not decide the final
theorem.
\end{remark}

\par\Needspace{8\baselineskip}
\begin{question}[Undecidable monodromy over a rational singularity]\label{q:rational}
Can the fixed germ of
Theorem~\ref{thm:fixed-threefold-monodromy-undecidable} be chosen
so that the common deformation base itself has rational
singularities, still with undecidable detection of loops by
finite-dimensional complex local systems? More precisely, can
the isolated normal three-dimensional factor in
Theorem~\ref{thm:arbitrary-groups-threefold-deformations} be
taken rational for a group with this detection problem?
Rationality of the smooth threefold gives no such condition
on its deformation base.
\end{question}

\end{document}